\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.15in,textheight=9in,centering,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,unicode,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={The arithmetic of the middle canonical syzygy in odd genus},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Green's conjecture for canonical curves in positive characteristic}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{seriesprop}{Proposition}
\DeclareMathOperator{\Cliff}{Cliff}
\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\coker}{coker}
\title{The arithmetic of the middle canonical syzygy\\ in odd genus}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.}}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a general smooth curve \(C\) of genus \(2k+1\ge3\) in characteristic
\(p>0\), we prove that \(K_{k,1}(C,\omega_C)\) vanishes exactly when
the prime-to-\(p\) part of \(k\) is less than \(p\). In this case the
smooth curves with a middle canonical syzygy are precisely those of
gonality at most \(k+1\). Otherwise every smooth curve of that genus
has such a syzygy, contrary to Green's prediction at maximal
Clifford index. The first failure of generic Green vanishing occurs
in genus \(2p+3\). On the stack of integral stable curves the horizontal
part of the syzygy divisor is \(k\) times the reduced closure of the
characteristic-zero Hurwitz divisor. We compute the vertical multiplicity
from row \(k-1\) of Pascal's triangle by comparing Koszul kernels modulo
powers of \(p\) on a lift of a rational nodal curve. A determinant of
consecutive evaluations excludes limits of degree-\(k+1\) pencils
there, so the order is entirely vertical. After division by this power of \(p\), the
determinant detects pencils of degree at most \(k+1-s\) on partial
normalizations at some \(s\ge0\) nodes.
\end{abstract}

\section{The support of the middle syzygy}

In genus nine and characteristic three, our rational nodal curve has
six middle syzygies. Semicontinuity bounds the generic dimension by
six. Why should even one survive? We compute the order of the syzygy
determinant on a lift of the curve and use the geometry of pencils
to show that this order comes entirely from the special fiber.

We work over algebraically closed fields in geometric statements.
Curves are connected and projective, and genus means arithmetic genus.
We specialize in proper flat families of stable curves over discrete
valuation rings (DVRs), allowing field extensions.
A pencil is a line bundle with a chosen two-plane of sections.
We allow base points. For a smooth or integral nodal curve \(C\), put
\(V=H^0(C,\omega_C)\) and \(R=\bigoplus_{j\ge0} R_j\), with
\(R_j=H^0(C,\omega_C^j)\) for \(j\ge0\) and \(R_j=0\) for \(j<0\).
Write \(K_{i,j}=K_{i,j}(C,\omega_C)\) for the middle homology of
\[
 \bigwedge^{i+1} V\otimes R_{j-1}\longrightarrow
 \bigwedge^i V\otimes R_j\longrightarrow
 \bigwedge^{i-1} V\otimes R_{j+1}.
\]
The term removing the \(a\)-th factor multiplies by it with sign \((-1)^{a-1}\).

For \(g=2k+1\), put \(q=k-1\). The \emph{digit condition} asks for integers \(a,b\) with
\begin{equation}\label{eq:1}
 k=q+1=bp^a,\qquad a\ge 0,\quad 1\le b<p .
\end{equation}

Write \(\mathcal I_g\) for the stack of geometrically integral stable
curves of genus \(g\). A curve in \(\mathcal I_{2k+1}\) lies in
\(\mathcal P_{k+1}\) if it
admits a pencil of degree at most \(k+1-s\) after normalizing some
\(s\ge0\) distinct nodes.

On smooth curves this means gonality at most \(k+1\). Support below
refers to geometric points. The map \(\Delta\) is the induced middle
differential and \(L(q,p)\) the valuation of a Grassmannian determinant.

\begin{theorem}\label{thm:1}
Let \(g=2k+1\ge3\) and work in characteristic \(p>0\).
On \(\mathcal I_g\) the support is given set-theoretically by
\[
 \{[C]:K_{k,1}(C,\omega_C)\ne0\}
 =
 \begin{cases}
  \mathcal P_{k+1} & \text{if \eqref{eq:1} holds},\\
  \mathcal I_g & \text{if \eqref{eq:1} fails}.
 \end{cases}
\]
In particular the general smooth curve has \(K_{k,1}=0\) exactly
under \eqref{eq:1}. Over \(\mathbb Z_{(p)}\) the determinant of
Lemma~\ref{thm:8} has vertical multiplicity \(L(q,p)\) given by
\eqref{eq:4}. After division by \(p^{L(q,p)}\), its zero set on the
special fiber is \(\mathcal P_{k+1}\) in both cases. The full
divisor on \(\mathcal I_g\) over \(\mathbb Z_{(p)}\) is
\[
  \operatorname{div}(\det\Delta)=k\,\overline{\mathcal H}_{k+1}
                      +L(q,p)\,[\mathcal I_{g,\mathbb F_p}],
\]
where \(\overline{\mathcal H}_{k+1}\) is the reduced closure of the
smooth characteristic-zero locus of gonality at most \(k+1\).
\end{theorem}

Equivalently, the generic vanishing holds precisely when every entry in
row \(q\) of Pascal's triangle is a unit modulo \(p\).
For \(p=2\) the good odd genera are \(2^{a+1}+1\), and for \(p=3\)
they are \(2\cdot 3^a+1\) and \(4\cdot 3^a+1\), with \(a\ge0\).
In genus thirteen the vanishing holds at \(3\) but fails at \(2\) and \(5\).

\subsection{Relation to Green's conjecture}
For a smooth curve of Clifford index \(c\), Green's conjecture predicts
\(K_{i,1}=0\) for \(i\ge g-1-c\). The test on a general curve is
\(K_{h,1}=0\) for \(h=\lfloor g/2\rfloor\). Canonical duality pairs
\(K_{h,1}\) with \(K_{\lceil g/2\rceil-2,2}\) up to a constant line.
In odd genus \(g\ge5\) a pencil of degree at most \(k+1\) has at least
\(k+1\) residual sections by Riemann--Roch, so \(c\le k-1\).
Thus failure of \eqref{eq:1} contradicts the prediction for
every curve of maximal Clifford index. At lower Clifford index the middle
group may lie outside the predicted vanishing range.

Vanishing in the linear strand propagates to higher indices. The
generated ample canonical bundle defines a finite morphism onto
its image, so \(R\) is finite over \(\operatorname{Sym} V\).
For \(i>0\) we have \(K_{i,0}=0\). Indeed exterior comultiplication
splits by choosing one face of each basis monomial. Thus a minimal
graded free resolution of \(R\) has shifts at least \(i+1\) at step
\(i>0\). If this shift is absent, a generator of degree \(i+2\) at
step \(i+1\) would have zero differential. It could not be a
boundary, since the image of the next differential lies in the
irrelevant ideal times the free module.

In every characteristic the general smooth curve of genus \(g\ge3\)
has Clifford index \(\lfloor(g-1)/2\rfloor\). For a contributing
bundle \(L\) put \(r=h^0(L)\) and \(s=h^0(\omega_C L^{-1})\),
so \(r,s\ge2\). Its Clifford value is \(g+1-r-s\). The desired
lower bound is equivalent to
\[
 r+s\le\lfloor g/2\rfloor+2,\qquad\text{or equivalently}\qquad
 2(r+s)-4\le g .
\]
The zero count on the normalization in Section~\ref{sec:clifford}
gives \(rs\le g\), which suffices since \((r-2)(s-2)\ge0\).
Smoothing a pencil of degree \(\lfloor(g+3)/2\rfloor\) gives the
opposite bound. In genus three we use the usual value one when
no bundle contributes.

\begin{corollary}\label{thm:2}
For every prime \(p\), the generic prediction holds for \(3\le g\le2p+2\)
and fails at \(g=2p+3\). No uniform sufficient bound of the form
\(p\ge c g+o(g)\) can hold with \(c<1/2\).
\end{corollary}
\begin{proof}
If \(g=2q+3\le2p+2\), then \(q<p\), so row \(q\) consists of
units. For \(g=2h\le2p+2\) we have \(h-2<p\), and the test from
genus \(2h-1\) in Proposition~\ref{thm:9} applies. These positive
cases also follow from \cite[Theorem~1.5]{RS}. At \(q=p\) the entry
\(\binom p1\) vanishes modulo \(p\). Along these failures
\(p/(2p+3)\to1/2\), so any proposed bound with \(c<1/2\)
is satisfied for all sufficiently large primes in this sequence.
\end{proof}

The exceptional set in odd genus is
\begin{equation}\label{eq:2}
 \mathcal B_g=\{p\text{ prime}:p\le q,\ (q+1)/p^{v_p(q+1)}\ge p\}.
\end{equation}
Let \(p_{\min}(g)\) be the least integer \(P\ge2\) such that all primes
\(p\ge P\) give generic vanishing. For \(q=0,1\) it is 2. For
\(q\ge2\), let \(P_q\) be the largest prime at most \(q\). Then
\[
 p_{\min}(2q+3)=P_q+1.
\]
Indeed, Bertrand's postulate applied to \(\lfloor(q+1)/2\rfloor\)
gives \(P_q>(q+1)/2\) for \(q\ge3\), and this also holds for \(q=2\).
Thus \(P_q<q+1<2P_q\), so \(P_q\) belongs to \(\mathcal B_g\).

\subsection{Previous results and the role of specialization}
A positive order on a lift can be misleading. In
\(\mathbb Z_{(p)}[x]_{(p,x)}\) the lift \(x=0\) gives order one
for \(x+p\), yet the zero divisor is horizontal. We must exclude
the closure of the characteristic-zero pencil divisor where we
measure the order. Our nodal curve admits no such limit of pencils of
degree \(k+1\), by Lemma~\ref{thm:7}. In the opposite direction
we lift a separable map on the normalization and reglue pairs in
its fibers. This lift retains the nodes.

Aprodu, Farkas, Papadima, Raicu and Weyman \cite[\href{https://arxiv.org/pdf/1810.11635v3}{Theorem~1.2}]{AFPRW}
used the tangent surface to prove generic vanishing for
\(p\ge(g+2)/2\). Raicu and Sam \cite[Theorem~1.5]{RS} obtained
\(p\ge\lfloor(g-1)/2\rfloor\) using K3 carpets. This covers the
positive range in Corollary~\ref{thm:2}. The generic dimensions
one in genus seven at \(2\) and six in genus nine at \(3\) were
known from work of Schreyer and Mukai, respectively, as recalled
in \cite[Introduction]{BS}. The data in \cite[\href{https://arxiv.org/pdf/1804.08011v1}{Remark~5.2}]{ES}
and \cite[\href{https://arxiv.org/pdf/1803.10481v1}{Table~1 and Remark~2.1}]{BS} suggested further failures.
Formula \eqref{eq:2} recovers the predicted odd-genus exceptions
through genus fifteen. The support calculation alone does not
give the corresponding generic dimensions.

Farkas \cite[Question~5.5]{F} asks when Green's conjecture fails
for every smooth curve of a given genus at \(p<(g-1)/2\)
and how this relates to
Koszul modules. Our criterion concerns universal \emph{middle
nonvanishing} in odd genus, with the Clifford index qualification
above. The connection is particularly direct for \(n=3+p^a\),
\(a\ge1\). For zero resonance and \(\dim W=2n-3\), Raicu and
VandeBogert \cite[\href{https://arxiv.org/pdf/2306.14282v2}{Theorem~7.1(ii)}]{RV} obtain a one-dimensional piece in degree
\(2n-8\). Generation in degree zero then forces nonvanishing in
degree \(n-3\). We compute the determinant in this last degree for
arbitrary \(n\ge3\). The resulting vertical orders complement the
characteristic-zero divisor comparison of \cite[\S3]{AFRW},
reviewed in \cite[\S2.4]{F}.

Our curve is Fedorchuk's dilation of a nodal projective line
\cite[\S\S4--5]{Fe}. His proof uses Park's secant construction
\cite[\S3, diagram~(3-1) and Lemma~3.1]{P}. In characteristic zero
Fedorchuk proves the critical vanishing for every disjoint choice
of pairs when the multiplier has order greater than \(\lceil g/2\rceil\).
His Petri theorem in arbitrary characteristic concerns the general
smooth curve and uses a special choice of valuations
\cite[Theorems~1.1 and 1.2]{Fe}. Here we need a numerical bound
for every disjoint configuration in the indicated degree range.
Each retained pair contributes \(a-1\) zeros to a determinant of
\(a\) consecutive evaluations. Releasing a pair costs one degree,
lowering the degree bound for the determinant by \(a\). The same
count gives the expected dimension of linear series on partial
normalizations in Section~4.2.

We compare the linear strand with a Koszul kernel over a field
and over quotients of a DVR by powers of its uniformizer. The choice
of model matters even for vanishing. At \(g=2p^a+1\), \(a\ge2\),
the tangent surface has an extra syzygy
\cite[\href{https://arxiv.org/pdf/1810.11635v3}{Theorems~5.1--5.2 and \S5.9}]{AFPRW}, whereas the dilation
curve has none. Both adjacent even genera use the same good value
\(q=p^a-1\). For special curves the question becomes how quickly
the spaces of pencils grow with degree. Theorem~\ref{thm:10}
gives a sufficient condition, illustrated by the genus-ten
comparison in Section~6.

\section{An integral Koszul determinant}

We first compute a determinant that depends only on the linear system.
For a base-point-free system on a Grassmannian, the sheaf Koszul
complex of its generating sections is exact. After taking cohomology, two adjacent columns
produce a square matrix. The other columns measure the failure of the
natural map from divided powers to symmetric powers to be an isomorphism
over the base ring.

For a free module \(U\) of rank \(n=q+3\), take \(m=2n-3\) and a rank \(m\) direct
summand \(W\subset\bigwedge^2 U\). Write \(S^a\) for symmetric powers, \(D^a\) for
divided powers. For \(e\ge0\) define the following map first on
\(\bigwedge^2 U\otimes S^eU\) and then restrict the first factor to \(W\).
\begin{equation}\label{eq:3}
\begin{aligned}
 \Phi_{W,e}\colon W\otimes S^e U &\longrightarrow
 L_e=\ker\big(U\otimes S^{e+1}U\longrightarrow S^{e+2}U\big),\\
 (u\wedge v)f &\longmapsto u\otimes vf-v\otimes uf .
\end{aligned}
\end{equation}
The cokernels form the Koszul module, graded by \(e\). Exactness
of the polynomial Koszul complex identifies \(L_e\) with the image
of the full exterior-square map. Hence the module is generated in
degree zero. Here \(q=\dim U-3\) is intrinsic to the system,
whereas the degree \(e\) can vary.
At \(e=q=n-3\) the map to \(L_q\) is square, since
\[
 n\binom{n+q}{q+1}-\binom{n+q+1}{q+2}=m\binom{n+q-1}{q}.
\]
Multiplication splits in every degree by separating the first letter
of each monomial in an ordered basis. Thus \(L_e\) is free and
commutes with base change.

Let \(A\) be an unramified discrete valuation ring of mixed characteristic \((0,p)\),
with uniformizer \(p\). Suppose the special fiber of the linear system \(W\) has no
base point on the Grassmannian of rank-two quotients of \(U\), geometrically.
Equivalently the annihilator of \(W\) contains no nonzero decomposable bivector after
extending the residue field. By properness the image of the base
locus is closed, hence empty since it misses the closed point.

\begin{theorem}\label{thm:3}
Under these assumptions \(\Phi_{W,q}\) is invertible over the fraction field.
Its determinant has valuation
\begin{equation}\label{eq:4}
\begin{split}
 L(q,p)=v_p(\det\Phi_{W,q})&=\sum_{j=1}^{s} B_j
        \left(v_p\binom qj-v_p\binom q{j-1}\right),\\
 s&=\lfloor q/2\rfloor,\qquad
 B_j=\frac{q-2j+1}{q+2}\binom{2j}{j-1}\binom{2q+2-2j}{q-j}.
\end{split}
\end{equation}
For \(s\ge1\), \(B_1>\cdots>B_s>0\). In particular the residue map is invertible
precisely under \eqref{eq:1}. The same test applies to every base-point-free \(W\)
over an algebraically closed field of characteristic \(p\), by lifting a basis to its
Witt ring.
\end{theorem}

\begin{proof}
Set \(G=\operatorname{Gr}(2,U)\) in the
quotient convention, with quotient \(Q\) and \(\mathcal O_G(1)=\det Q\). Put
\(F_a(t)=S^a Q\otimes(\det Q)^t\). On the flag \(U\twoheadrightarrow
Q\twoheadrightarrow H\), let \(J=\ker(Q\to H)\), where \(H,J\) are lines. Over \(G\)
the line bundle \(H^{a+t}J^t\) has direct image \(F_a(t)\) and no higher images for
\(a\ge0\). Over \(\mathbb P(U)\) of quotient lines \(H\), the same flag is the
projective bundle of quotient lines \(J\) of \(M=\ker(U\to H)\).

It follows by the cohomology of projective space that \(F_a(t)\) is acyclic for
\(-(n-2)\le t\le-1\), over the ring as well as over a field. For \(t=0\) its
cohomology is \(S^a U\) in degree zero. For \(t=1\) the sequence for \(M\) twisted by
\(H^{a+1}\) gives \(L_a\) in degree zero and nothing else. Under these identifications
the map induced by a Pl\"ucker section \(u\wedge v\) is \eqref{eq:3} up to one common
sign, by contracting with the quotient to \(H\).

For \(t\ge0\), put \(s_b=\binom{n+b-1}{b}\) for \(b\ge0\), \(s_{-1}=0\). Over the
residue field the Euler characteristic is
\begin{equation}\label{eq:5}
 D(a,t)=s_{a+t}s_t-s_{a+t+1}s_{t-1}.
\end{equation}
Indeed the second projection gives \(H^{a+t}S^t M\), and the filtration of \(S^t U\)
has factors \(S^{t-i}M\otimes H^i\). Removing the factors with
\(i>0\) gives \([S^tM]=[S^tU]-[H\otimes S^{t-1}U]\) in the
Grothendieck group, without any splitting assumption.

\emph{Torsion in the other columns.} Resolve zero by the exact Koszul complex of the
base-point-free system \(W\), tensored by \(F_q(1)\). Column \(-i\) is \(\bigwedge^i
W\otimes F_q(1-i)\), \(0\le i\le m\). Columns \(0,-1\) give \eqref{eq:3} and columns
\(-2\) through \(-(n-1)\) are acyclic. For \(i=m-h\), \(0\le h\le n-3=q\), relative
Serre duality and \(\omega_G=\mathcal O_G(-n)\) up to a constant line give the dual
bundle
\begin{equation}\label{eq:6}
        F_q(1-i)^\vee\otimes\omega_G
           \simeq D^q Q(-1-h)
\end{equation}
up to a constant line. Here \(Q^\vee=Q\otimes(\det Q)^{-1}\). The dimension of the
Grassmannian fibers is \(2n-4\), even.

The natural map from invariants in \(Q^{\otimes q}\) to coinvariants gives
\begin{equation}\label{eq:7}
               0\longrightarrow D^q Q\longrightarrow S^q Q
                  \longrightarrow T\longrightarrow0.
\end{equation}
In a two-element frame the orbit sums give diagonal entries
\(\binom qj\), with no factorial denominators. Over \(A\) these are nonzero
divisors. It can acquire a kernel on the special fiber. Thus \(T\) is torsion, and the
middle bundle after twisting by \(-1-h\) is acyclic. All columns with \(i\ge n\) are
acyclic rationally. This proves invertibility over the fraction field.

Keeping the remaining columns as a complex gives an annihilator for
the cokernel as well as its length. Write \(C=\coker\Phi_{W,q}\).
For a sheaf \(P\) on \(G\) use the truncated complex
\[
 \mathcal K(P)^{-h}=\bigwedge^h W\otimes P(-1-h),
                 \qquad 0\le h\le q ,
\]
with the Koszul differential and zero terms elsewhere. We claim that
\(R\Gamma(\mathcal K(T))\) is concentrated in degree zero, where it
is \(\operatorname{Ext}^1_A(C,A)\) up to a free line.

Indeed the two rightmost columns form a subcomplex with derived
global sections \(C\) in degree zero, since \(\Phi_{W,q}\) is
generically invertible between free modules. The full complex
resolves zero, so the quotient gives \(C[1]\). Its derived \(A\)-dual is
\(\operatorname{Ext}^1_A(C,A)[-2]\), since \(C\) has finite length.
On the other hand, dualizing the quotient by relative Serre duality
gives \(R\Gamma(\mathcal K(D^q Q))[-1]\) up to a free line. In fact
the column indexed by \(i=m-h\) moves to degree
\(i-(2n-4)=1-h\). The exterior pairings into \(\det W\) identify
the differential up to signs, with the same determinant line
in every degree. The acyclic intermediate columns form a removable
end of the complex. By \eqref{eq:7} and the acyclicity of the terms of
\(\mathcal K(S^q Q)\), we have
\(R\Gamma(\mathcal K(D^q Q))\simeq R\Gamma(\mathcal K(T))[-1]\).
Comparing the two descriptions after the second shift proves the claim.

Over a DVR, \(C\) and \(\operatorname{Ext}^1_A(C,A)\) have the same
elementary divisors. Every scalar annihilating \(T\) kills its complex,
hence the derived cohomology and therefore \(C\). Taking the
alternating sum \(\chi_\ell\) of cohomology lengths gives
\begin{equation}\label{eq:8}
              L(q,p)=\sum_{h=0}^{q}(-1)^h\binom mh\chi_\ell(T(-1-h)).
\end{equation}

\emph{Counting the weights.} Put \(a_j=v_p\binom qj\). Pull \eqref{eq:7} to the flag.
The filtration by the number \(j\) of factors from \(J\) is preserved, with the
indicated diagonal scalars on the line quotients. Injectivity on each graded piece
gives the corresponding filtration of the cokernel. Its \(j\)-th
quotient is \(H^{q-j}J^j\) modulo \(p^{a_j}\), so filtering by powers
of \(p\) gives \(a_j\) copies of the residue line. Pullback preserves
cohomology by flatness and the projective bundle formula. Since
\(a_j=a_{q-j}\) and \(a_0=0\), the weight sum is a signed sum in the
Grothendieck group of intervals \(j,\ldots,q-j\) with coefficients
\(a_j-a_{j-1}\). Each interval comes from the filtration of
\(S^{q-2j}Q(j)\). Hence
\[
 \chi_\ell(T(-1-h))=\sum_{j=1}^s(a_j-a_{j-1})
                       \chi(F_{q-2j}(j-1-h)_{\mathbb F}),
\]
where \(\mathbb F\) is the residue field. The smallest twist is
at least \(-q\), so only \(0\le h<j\) can contribute. This gives
\eqref{eq:4} with
\begin{equation}\label{eq:9}
              B_j=\sum_{h=0}^{j-1}(-1)^h\binom mh D(q-2j,j-1-h).
\end{equation}

\emph{Evaluation and strict monotonicity.} For completeness write
\((c)_t=c(c+1)\cdots(c+t-1)\). Substituting \eqref{eq:5} gives
\[
 D(a,t)=s_a\frac{(n+a)_t(n-1)_t}{(a+2)_t\,t!}.
\]
Multiplying its generating series by \((1-z)^{2n-3}\) changes the two upper parameters
to \(2-n,a+3-n\), leaving the lower parameter \(a+2\). To see this formally, the
normalized series with upper parameters \(u,v\) and lower \(w\) is the unique series
\(Y(0)=1\) solving
\(z(1-z)Y''+[w-(u+v+1)z]Y'-uvY=0\), by coefficient comparison over \(\mathbb Q\).
Substituting \(Y=(1-z)^{w-u-v}Z\) gives the equation with upper parameters
\(w-u,w-v\). Here \(u=n+a,\ v=n-1,\ w=a+2\), so \(w-u-v=3-2n\).
The two negative rising factorials have cancelling signs.
Putting \(a=q-2j\) and \(t=j-1\) in the transformed series,
we obtain the coefficient in \eqref{eq:9} as
\[
 s_a\binom{n-2}{t}\binom{n-3-a}{t}\Big/\binom{a+t+1}{t},
\]
where \(n-3-a=2j\) and \(a+t+1=q-j\). Cancelling factorials gives
\eqref{eq:4}. For \(1\le j<s\) put \(f(x)=(2x+1)(x+1)/(x(x+2))\). Then
\[
 \frac{B_{j+1}}{B_j}
   =\frac{q-2j-1}{q-2j+1}\frac{f(j)}{f(q-j)}<1.
\]
Indeed \(f(x)=2-(x-1)/(x(x+2))\) lies in \((2-1/x,2]\) for
positive integers. With \(D=q-2j+1\) we have
\((1-2/D)f(j)\le2-4/D<2-1/(q-j)<f(q-j)\).

Set \(B_{s+1}=0\). Summation by parts writes \eqref{eq:4} as \(\sum_{j=1}^s
(B_j-B_{j+1})a_j\). It is zero exactly when the entire row consists of units. In
characteristic \(p\), writing \(q=\sum q_i p^i\) gives
\((1+z)^q=\prod_i(1+z^{p^i})^{q_i}\). Every coefficient through \(q\) survives
precisely when all digits below the leading digit are \(p-1\). If a lower digit is
smaller, the coefficient of \(z^{(q_i+1)p^i}\) at that position is
missing, with \((q_i+1)p^i\le q\). Adding one to \(q\) gives
\eqref{eq:1}. For \(q=0,1\) the sum is empty. Finally any lifted
basis over the Witt ring has a unit maximal minor and thus spans
a direct summand.
\end{proof}

For \(q\ge1\) this also computes the content of the universal
determinant. On the Grassmannian of \(m\)-planes \(W\) over
\(\mathbb Z\), let \(\mathcal R\) be the reduced closure of the
characteristic-zero divisor where the system has a base point.
Then
\[
 \operatorname{div}(\det\Phi_{W,q})=(n-2)\mathcal R
                   +\sum_p L(q,p)\,[\operatorname{Gr}(m,\textstyle\bigwedge^2 U)_{\mathbb F_p}].
\]
Over characteristic zero the Koszul divisor is \(n-2\) times the
reduced resonance divisor \cite[Theorem~3.4]{AFRW}. In the quotient
convention a decomposable form annihilating \(W\) is exactly a base
point, so this gives the horizontal part. The generic point of
each prime fiber has a base-point-free system, since a
general collection of \(m\) hyperplanes misses a variety of dimension
\(m-1\). Its local ring is a DVR with uniformizer \(p\), so
Theorem~\ref{thm:3} gives the remaining coefficients.

The same calculation bounds the elementary divisors. Put
\(E=\max_{0\le j\le q}v_p\binom qj\). For every base-point-free
system in Theorem~\ref{thm:3}, the cokernel over \(A\) is killed by
\(p^E\), since this holds in each frame of \(T\). Thus for the
nullity \(z\) after reduction,
\[
             z\le L(q,p)\le E z .
\]
In fact, if \(q+1=bp^a\) with \(p\nmid b\), then
\(E=\lfloor\log_p b\rfloor\) by Farhi's binomial lcm identity
\cite[\href{https://arxiv.org/pdf/0906.2295v2}{Theorem~1}]{Fa}. To see this directly, put \(r=\lfloor\log_p(q+1)\rfloor\).
In the factorial formula for \(v_p\binom qj\), a power \(p^i\)
contributes one exactly when \(j\bmod p^i>q\bmod p^i\).
Only \(a<i\le r\) can contribute. For these \(i\) we have
\(q\bmod p^i<p^i-1\), so \(j=p^r-1\le q\) attains every carry.
Thus whenever \(b<p^2\) we have \(z=L(q,p)\) for every
base-point-free system over the field, by lifting. Section~7.1
exhibits two base-point-free systems with \(E=2\) and different nullities.
For \(q=p\), all the interior entries of the row have valuation one,
so \(L(p,p)=B_1\). We give a direct proof on the special fiber as well.

\begin{proposition}[The first obstruction]\label{thm:4}
For \(q=p\) and \(W\) base-point-free over the field, both the kernel and the cokernel
of \eqref{eq:3} at \(e=q\) have dimension \(\binom{2p}{p-2}\).
\end{proposition}

\begin{proof}
Put \(C_0=S^{p-2}Q\otimes\det Q\). The map \(D^pQ\to S^pQ\) over the field has image
the span of pure \(p\)-th powers, and both its kernel and cokernel are isomorphic to
\(C_0\). Indeed the polarized derivative \(S^p Q\to Q\otimes S^{p-1}Q\) has kernel the
two pure powers in each frame. Its image lies in the kernel of multiplication by
Euler's identity and equals that kernel by the ranks. The rank-two Koszul sequence
identifies the kernel of multiplication with \(C_0\). Dualizing the cokernel
description for \(Q^\vee\) gives the kernel description since \(p-2<p\).

Let \(I\) be the image of the power map. In \eqref{eq:6},
\(C_0(-1-h)=S^{p-2}Q(-h)\) is acyclic for \(h>0\), and for \(h=0\)
has just \(H^0=S^{p-2}U\). The sequence from \(I\) to \(S^pQ\)
with quotient \(C_0\) shows that \(I(-1)\) has only
\(H^1=S^{p-2}U\). The sequence from \(C_0\) to \(D^pQ\) with quotient
\(I\) now gives \(S^{p-2}U\) in degrees zero and one after twisting
by \(-1\). For \(h>0\) both sequences give acyclicity. After Serre
duality the surviving high column thus has dimension
\(\dim S^{p-2}U\) in total degrees \(-1,-2\). The full complex resolves zero, so the
low complex has these dimensions in degrees \(0,-1\). Finally \(n=p+3\) gives \(\dim
S^{p-2}U=\binom{2p}{p-2}\).
\end{proof}

\section{Secants and the linear strand in arbitrary characteristic}

The linear strand of a surface swept out by secants gives the
\emph{kernel} in \eqref{eq:3}, while the Koszul module is its
\emph{cokernel}. A square map can have zero kernel over a DVR and
acquire a kernel modulo every positive power of its uniformizer.
We therefore test the coefficients of cycles over the ring in use.

Let \(P_j\) be the polynomials of degree at most
\(j\), regarded as binary forms of degree \(j\). Put \(V_0=P_g\), and
\(D=\operatorname{Sym}^2\mathbb P^1=\mathbb P^2\). Let \(B\) be a plane conic. The
three cases we need are the dilation conic, the diagonal conic in odd characteristic,
and a double line. Write
\[
 \sigma:\mathbb P^1_x\times\mathbb P^1_y\longrightarrow D,\qquad
 (x,y)\longmapsto[1:x+y:xy],\qquad Z=\sigma^{-1}(B).
\]
In each case \(Z\to\mathbb P^1_x\) is required to be finite flat of
degree two. The reduced tangent surface in characteristic two will
be treated separately. On \(D\) let \(E\) be the rank-two bundle
of restrictions of degree \(g\) forms to the universal length-two
divisor. Its evaluation sequence is
\begin{equation}\label{eq:10}
 0\longrightarrow P_{g-2}\otimes\mathcal O_D(-1)
  \longrightarrow V_0\otimes\mathcal O_D\longrightarrow E\longrightarrow0,
\end{equation}
since a form vanishing on a pair is a multiple of its binary quadratic. Set
\(\pi\colon Y=\mathbb P_B(E|_B)\to B\) in the quotient convention,
with tautological bundle \(\mathcal H\). The inclusion
\(Z\subset Y\) is evaluation at the marked member \(x\) of the pair. It is a relative
Cartier divisor of degree two. Indeed degree \(g\) forms separate every length-two
subscheme, and the marked subscheme is flat over \(B\) and Cartier
on each ruling. This also works on the double line.

For each coefficient ring \(R\), including a DVR \(A\) with uniformizer
\(\pi_A\) and each \(A/(\pi_A^b)\), form the image algebra
\[
 A_{B,R}=\operatorname{im}\left(
 \operatorname{Sym}_R(V_{0,R})\longrightarrow
 \bigoplus_{j\ge0}H^0(Y_R,\mathcal H_R^j)\right).
\]
We suppress \(R\) in the notation. Only degrees zero, one and two
enter \(K_{i,1}(A_B)\). We assume no base change property for the
image algebra.

For \(d=i+1\), \(e=g-i-2\), \(1\le i\le g-2\), put \(U=P_d^\vee\). The identification
\begin{equation}\label{eq:11}
 \bigwedge^2P_d \simeq H^0(D,\mathcal O_D(d-1)),\qquad
 f\wedge l\longmapsto \frac{f(x)l(y)-l(x)f(y)}{y-x}
\end{equation}
holds also in characteristic two. The numerator vanishes on the diagonal and the
quotient is symmetric. Multiplication by \(y-x\) restores the
alternating monomial pairs, whose ordered monomials are disjoint.
This proves injectivity in every residue characteristic and hence
unimodularity by equality of ranks. Let \(W_B\subset\bigwedge^2 U\)
be the image of the dual of restriction to \(B\). The plane conic
sequence and \(H^1(\mathbb P^2,\mathcal O(t))=0\) give a surjection
onto a free module of rank \(2d-1\), so \(W_B\) is a direct summand.

\begin{proposition}\label{thm:5}
There is a kernel identification
\begin{equation}\label{eq:12}
          K_{i,1}(A_B)\simeq \ker \Phi_{W_B,g-i-2}.
\end{equation}
For the dilation conic of Section~4 the same identification holds over
a discrete valuation ring and over each of its quotients by a power
of the uniformizer, provided the two multipliers \(\rho,\rho^{-1}\)
are units and remain distinct on reduction.
\end{proposition}

\begin{proof}
The extra linear sections on \(Y\) measure precisely the failure of descent at the
marked points. For the projection \(\alpha:Z\to\mathbb P^1_x\), the sequence of the
divisor of bidegree \((2,2)\) gives
\begin{equation}\label{eq:13}
    0\longrightarrow\mathcal O\longrightarrow\alpha_*\mathcal O_Z
      \longrightarrow\mathcal O(-2)\longrightarrow0.
\end{equation}
Indeed the last term is \(R^1\operatorname{pr}_{x*}\mathcal O(-2,-2)\). Restricting
\(\mathcal H\) from \(Y\) to \(Z\) preserves all global sections since the kernel has
relative degree \(-1\) over \(B\), with zero direct images. Since
\(\mathcal H|_Z=\alpha^*\mathcal O(g)\) and \(H^1(\mathcal O(g))=0\)
on the line, \eqref{eq:13} identifies the quotient of
\(H^0(Y,\mathcal H)\) by \(V_0\) with \(P_{g-2}\).

Let \(M_Y=\ker(V_0\otimes\mathcal O_Y\to\mathcal H)\), and
\(M_x=\ker(V_0\otimes\mathcal O_{\mathbb P^1}\to\mathcal O(g))=P_{g-1}\otimes\mathcal
O(-1)\). From
\[
 0\to\bigwedge^d M_Y\to\bigwedge^d V_0\otimes\mathcal O_Y
             \to\bigwedge^{d-1} M_Y\otimes\mathcal H\to0
\]
and \(H^1(Y,\mathcal O_Y)=H^1(B,\mathcal O_B)=0\) by the plane conic sequence, we get
the group of cycles with coefficients in \(H^0(Y,\mathcal H)\), modulo boundaries, as
\(H^1(Y,\bigwedge^d M_Y)\). Here cycles are the global sections of the rightmost
bundle by the evaluation sequence. Boundaries have their coefficients in \(V_0\). To
have a cycle for \(A_B\) requires exactly that the coefficient image under
\eqref{eq:13} vanish. On \(Z\), \(M_Y=\alpha^*M_x\). Restriction followed by
\eqref{eq:13} gives
\begin{equation}\label{eq:14}
 H^1(Y,\bigwedge^d M_Y)\longrightarrow
 H^1(\mathbb P^1,(\bigwedge^d M_x)(-2)).
\end{equation}
The coefficient condition is precisely the kernel of \eqref{eq:14}. Indeed the
corresponding connecting map on the line from \(H^0((\bigwedge^{d-1}M_x)(g-2))\) is
injective since \(H^0(\mathcal O(-2))=0\). Naturality of the two evaluation sequences
identifies the image of each cycle under \eqref{eq:14} with this connecting map
applied to its coefficient image. The inclusion
\(\bigwedge^{d-1}M_x\hookrightarrow\bigwedge^{d-1}V_0\otimes\mathcal O\),
twisted by \(g-2\), detects each coefficient. Thus the image vanishes
exactly when every coefficient belongs to \(V_0\). The products are
tested inside \(H^0(Y,\mathcal H^2)\), as required by the image definition.

We now compute \eqref{eq:14}. The pullback of the kernel in \eqref{eq:10} is a
subbundle of \(M_Y\) with quotient
\(\mathcal H^{-1}\otimes\pi^*(\det(E|_B))\). In the induced sequence of exterior powers the quotient is the
tensor product of the \((d-1)\)-st exterior power of the pulled-back kernel with this
line bundle, so has relative degree \(-1\). Thus the source is
\[
 \bigwedge^d P_{g-2}\otimes H^1(B,\mathcal O_B(-d)),
\]
and the target is \(\bigwedge^d P_{g-1}\otimes P_d^\vee\) by
\(H^1(\mathcal O(-d-2))=P_d^\vee\) on the line. The trace will
supply a divided difference, and contraction in the second factor
will give symmetric multiplication.

\emph{The trace.} The boundary for the conic embeds
\(H^1(B,\mathcal O_B(-d))\) in \(H^2(D,\mathcal O_D(-d-2))\).
Its dual is restriction in degree \(d-1\). Pullback along \(\sigma\)
takes this second group to
\[
 H^2(\mathbb P^1\times\mathbb P^1,\mathcal O(-d-2,-d-2))
   =P_d^\vee\otimes P_d^\vee .
\]
On a tensor \(f(x)l(y)\) the dual of this pullback is the divided
difference in \eqref{eq:11}, up to sign. To see this, put \(u=x+y\)
and \(v=xy\). The free algebra with basis \(1,x\) has relation
\(x^2-ux+v=0\). The functional \(a+bx\mapsto b\) generates the
dualizing module, since its pairing in this basis has matrix
\(\left(\begin{smallmatrix}0&1\\1&u\end{smallmatrix}\right)\).
On distinct pairs summing the two inverse Jacobians gives the
difference of the values divided by the difference of the roots.
This computes the trace on top forms. The identity holds first
over \(\mathbb Z[u,v]\), by restriction to the dense open of distinct
roots. The perfect pairing of this finite free algebra commutes
with base change, including to nonreduced rings and to characteristic two.

\emph{Multiplication.} The remaining operation multiplies each of the \(d\) factors of
\(P_{g-2}\) by the linear form \(t-y\), then takes \(H^2\) into \(\bigwedge^d
P_{g-1}\otimes H^2(\mathcal O(-d-2,-2))\). In fact the inclusion of the kernel at
\(\{x,y\}\) into the one at \(x\) removes the common factor \(t-x\) and leaves
\(t-y\). These two operations compute \eqref{eq:14} by naturality of the boundary of
\(Z\subset\mathbb P^1\times\mathbb P^1\) with respect to this multiplication. More
explicitly, before taking the boundary the map goes from \(\mathcal O_Z(-d,-d)\) to
\(\mathcal O_Z(-d,0)\) with the two exterior factors understood. After twisting the
defining sequence of \(Z\), the latter boundary takes values in \(H^2(\mathcal
O(-d-2,-2))\). This is exactly the projection \eqref{eq:13} on cohomology by the first
projection.

For \(b\ge d-1\) we have \(\bigwedge^d P_b\simeq S^{b-d+1}(P_d^\vee)\) in these
coordinates. Send a wedge to the determinant of evaluations in \(d\) variables
\(t_1,\ldots,t_d\), divided by the Vandermonde. The quotient is a symmetric section of
multidegree \(b-d+1\), hence a form of that degree on \(\operatorname{Sym}^d\mathbb
P^1=\mathbb P_{\mathrm{lines}}(P_d)\) in the convention of lines
of binary forms. Multiplication back by the Vandermonde proves
injectivity over every field by the disjoint alternating monomials.
Both ranks are \(\binom{b+1}d\), giving integral invertibility.

For \(b=g-2,g-1\) the two degrees are \(e,e+1\). The second operation
multiplies by \(\prod_\nu(t_\nu-y)\), whose coefficients in \(y\)
are the linear coordinates of the divisor up to a common sign.
Contracting the \(y\) copy of \(P_d^\vee\) thus gives symmetric
multiplication. On the alternating tensor furnished by the trace
this gives \eqref{eq:3} followed by the split inclusion
\(L_e\hookrightarrow U\otimes S^{e+1}U\), preserving its kernel.

For dilation, \(\rho^2-1\) is a unit by the reduction hypothesis.
The conic is a projective line over the base, and both projections
of \(Z\) are finite flat. The projective bundle computations,
divisor sequences and perfect pairings therefore compute the
kernel over each indicated ring itself. This proves \eqref{eq:12}.
\end{proof}

\section{The nodal test curve and the missing pencils}

\subsection{Dilation and the canonical section}

We now cut out the canonical linear system on the ruling.
Let \(\rho\) have order greater than \(\max(2,\lceil g/2\rceil)\).
Suppose the \(2g\) points \(b_j,a_j=\rho b_j\), \(1\le j\le g\),
are nonzero and pairwise distinct. Identifying each \(b_j\) with
\(a_j\) on the projective line gives an integral nodal curve \(X\)
of genus \(g\). The conic in \eqref{eq:12} is
\[
 B_\rho:\quad z\longmapsto [1:(1+\rho)z:\rho z^2].
\]
It is a smooth conic since \(1+\rho\ne0\). The cover \(Z\) is the union of the two
graphs \(y=\rho x,\ y=\rho^{-1}x\). Under \eqref{eq:11} restriction sends \(x^i\wedge
x^j\) to \((\rho^j-\rho^i)z^{i+j-1}/(\rho-1)\).

For several sections the corresponding determinant is a multiplicative
Wronskian. Given an
\(a\)-plane \(\Lambda\subset P_d\) with basis \(f_1,\ldots,f_a\), put
\[
  \mathcal W_\rho(\Lambda)(z)=z^{-\binom a2}
       \det\big(f_j(\rho^i z)\big)_{0\le i<a,\,1\le j\le a},
\]
defined up to a nonzero scalar. For \(d<\operatorname{ord}(\rho)\)
this is a nonzero polynomial of degree at most \(a(d-a+1)\).
Indeed, on expanding in monomials only distinct exponents contribute.
Their sum lies between \(\binom a2\) and \(ad-\binom a2\).
Choose a basis with distinct leading degrees \(m_1<\cdots<m_a\).
The top coefficient is the product of the leading coefficients times
the Vandermonde determinant in \(\rho^{m_1},\ldots,\rho^{m_a}\), which
is nonzero in every characteristic.

For \(a=2\), \(\mathcal W_\rho(\Lambda)/(\rho-1)\) is the restriction in
\eqref{eq:11} applied to \(f_1\wedge f_2\). Thus the kernel contains
no nonzero decomposable element for \(d<\operatorname{ord}(\rho)\).
This proves the base-point-free hypothesis of
Theorem~\ref{thm:3} when \(g=2q+3\) and \(d=q+2\). Indeed for \(i=k\)
the parameters in Proposition~\ref{thm:5} are then \(e=q\),
\(\dim U=q+3\) and \(\dim W_{B_\rho}=2q+3\).

Over a DVR \(A\) with uniformizer \(\pi\), take lifts of the
specified residue data \(\rho,b_j\) and put \(a_j=\rho b_j\).
The branch differences and \(\rho^2-1\) are units. We use \(X\)
also for the flat family obtained by identifying these disjoint
sections in pairs and for its base changes to \(A/(\pi^b)\).

\begin{lemma}\label{thm:6}
There are isomorphisms \(K_{i,1}(X,\omega_X)\simeq K_{i,1}(A_{B_\rho})\), also over the truncated rings of Proposition~\ref{thm:5}.
\end{lemma}

\begin{proof}
Let \(H(t)=\prod_j(t-a_j)\in V_0\). Its roots avoid \(0,\infty\)
and contain no dilation pair, since \(a_j=\rho a_i\) would give
\(b_j=a_i\). Thus \(H\) cuts each ruling once. This section is
\(B_\rho\), the normalization of \(X\). Modulo \(H\) the forms
\(H(t)/(t-a_j)\) give a basis by evaluation at the \(a_i\).
On the section their coordinates, up to a common unit, are
\[
 \prod_{l\ne j}(z-a_l)(z-b_l).
\]
Indeed the difference of the cross-products of \(H\) and \(H/(t-a_j)\)
at \(z,\rho z\), divided by \((\rho-1)z\), gives this product times
\(\pm\rho^{g-1}\) with a common sign. Multiplication by
\(dz/\prod_l(z-a_l)(z-b_l)\) gives the differentials
\(dz/((z-a_j)(z-b_j))\). Their residues at paired branches are
opposite, and the residue matrix on the \(a_i\) is diagonal with
unit entries. These form a canonical basis on \(X\).

A quadric in \(V_0\) vanishing on the section is \(H\) times a
global section of \(\mathcal H\) by the Cartier divisor sequence.
On \(Z\) the quadric descends from \(x\), so the image of the
other factor under \eqref{eq:13} is killed by \(H(x)\). This
polynomial is monic, hence the factor belongs to \(V_0\).
Conversely every multiple of \(H\) vanishes on the section.
Thus the quotient by \(H\) gives exactly
the linear forms and their quadratic relations on \(X\). Multiplication by \(H\) is
injective in the section algebra since it cuts a Cartier section. The Koszul complex
first on \(H\) and then on a complementary basis therefore computes the linear strand
on the quotient. Only the inclusion of the degree-two image in
\(H^0(X,\omega_X^2)\) is needed.

Over \(A\) the normalization sequence has quotient one copy of
\(A\) per node, via differences of values. It stays exact modulo
\(\pi^b\), also after tensoring by the square of the relative
dualizing bundle, so quadratic relations are detected on the
projective line. The residue matrix stays invertible, the section
is relative Cartier and multiplication by the monic \(H(x)\)
remains injective. The argument thus compares the two linear
strands over each \(A/(\pi^b)\), with the image algebra formed
over that quotient.
\end{proof}

\subsection{Limits of linear series}

Could the characteristic-zero pencil divisor pass through \(X\)?
Releasing a node in a smoothing costs one unit of degree on the
normalization. For \(a\) sections this lowers the degree bound on
the determinant by \(a\) but removes only \(a-1\) prescribed zeros.

\begin{lemma}\label{thm:7}
Let \(C=X\) or let \(C\) be a smooth curve specializing to \(X\).
If \(C\) has a line bundle of degree \(\delta<\operatorname{ord}(\rho)\)
with at least \(a\ge2\) independent sections, then
\[
                         a(g-\delta+a-1)\le g .
\]
In particular, for \(g=2q+3\), \(X\) cannot be the special fiber of a
family with geometrically smooth generic fiber carrying a pencil of
degree \(\le q+2\), even in mixed characteristic.
\end{lemma}

\begin{proof}
\emph{Specialization.} This step works for any integral nodal special
fiber. Negative degree gives no sections. For fixed \(\delta\ge0\)
and \(a\), existence of such a bundle is closed on smooth moduli.
Indeed it is \(\mathcal O(E)\) for an effective divisor \(E\).
On the relative product of \(\delta\) copies of the universal smooth
curve, the sum of the tautological graphs is relative Cartier,
including on the diagonals. Apply semicontinuity there and take
the proper image.

For a specialization from this locus, take a discrete valuation ring
by the local blowup argument of Section~5 applied to a component of
its closure through the special point. After completion and finite
extension we may assume that a bundle \(L\) and \(a\) independent sections
are defined over the fraction field, and that the nodes and branches
split. At a node of thickness \(e\) the completed local equation,
after absorbing a unit, is \(uv=\pi^e\), with \(\pi\) a uniformizer.
For \(e\ge2\) blowing up the closed point gives regular end charts
with \(\pi=ut\) or \(\pi=vt'\) and a middle chart
\(u'v'=\pi^{e-2}\). The exceptional curve is a smooth conic
\(UV=T^2\) for \(e=2\), even in characteristic two, and two lines
for \(e>2\). Iteration gives a regular surface with a reduced
chain of \(e-1\) rational curves. At thickness one the surface
was already regular.

The closure of a divisor is Cartier on this regular surface and
extends \(L\). Twisting by vertical
chain components makes the degrees on each chain either all zero or
zero except for a single entry equal to one. Indeed, since the full
fiber is principal, the intersection matrix of a chain has
diagonal \(-2\), adjacent entries \(1\) and absolute determinant \(e\)
by the tridiagonal determinant recurrence. The map
\((d_l)\mapsto\sum_l l\,d_l\bmod e\) annihilates the columns and is
surjective, so it identifies the cokernel with \(\mathbb Z/e\).
The zero vector and the unit vectors give all residue classes. Distinct
chains are disjoint. A node of thickness one already enforces gluing.

On a degree-zero chain the endpoints are related by a nonzero gluing scalar. On a
chain of total degree one, the section on the unique degree-one component is
determined by arbitrary values at its two ends. All other components transmit these
values by scalars. In both cases restriction to the strict transform
of the original component is injective on global sections. Glue its
fibers across each degree-zero chain by the indicated scalar. If \(s\)
chains have degree one, this gives a bundle on the partial normalization
releasing precisely those \(s\) nodes. Its degree is \(d=\delta-s\) by
constancy of total degree, and it has at least \(a\) independent sections
by semicontinuity. For a bundle on the special fiber itself take \(s=0\).

\emph{Counting zeros.} Pullback to \(\mathbb P^1\) gives
\(a-1\le d=\delta-s<\operatorname{ord}(\rho)\). Choose \(a\) independent
sections \(F=(f_1,\ldots,f_a)\) from the partial normalization and write
\(\Lambda\subset P_d\) for their span. At each retained pair there is a scalar
\(\lambda_j\ne0\) such that \(F(\rho b_j)=\lambda_j F(b_j)\), also
when both rows vanish. A single interpolation polynomial makes the
gluing equations hold row by row. For the set \(J\) of retained
indices take \(c(b_j)=\lambda_j\) for \(j\in J\), with \(c=0\)
if \(J\) is empty. In \(\mathcal W_\rho(\Lambda)\) work upwards
from the last row so each subtraction uses the original preceding row,
\[
       R_{i+1}\longleftarrow R_{i+1}-c(\rho^i z)R_i,
       \qquad R_i=F(\rho^i z),\quad i=a-2,\ldots,0 .
\]
For each \(j\in J\) the new row \(i+1\) vanishes at \(z=\rho^{-i}b_j\),
so we can factor \(\prod_{j\in J}(\rho^i z-b_j)\) from that row.
The product of all these factors divides \(\mathcal W_\rho(\Lambda)\)
since all \(b_j\ne0\). This counts zeros with multiplicity even when
different rows give the same root.
Consequently
\[
 (a-1)(g-s)\le a(\delta-s-a+1),
 \qquad\text{or equivalently}\qquad
 a(g-\delta+a-1)\le g-s .
\]
For \(g=2q+3\) and a pencil with \(\delta\le q+2\), the order hypothesis
holds by the choice of \(\rho\). The nonzero divided difference would
have at least \(g-s\) zeros and degree at most \(2(q+2-s)-2\),
a deficit of \(1+s\).
\end{proof}

The same count controls the dimension of linear series and supplies
the pencil used below. We take the usual scheme of linear series
on the fixed curve, identifying scalar isomorphisms of the line
bundle.

\begin{seriesprop}
Retain any \(N\) of the nodes of \(X\), normalizing the others.
For \(a\ge2\) and \(d<\operatorname{ord}(\rho)\), the space of
degree-\(d\) line bundles on this partial normalization with a chosen
\(a\)-plane of sections is empty if
\[
                 \beta=a(d-a+1)-(a-1)N
\]
is negative. Otherwise it is nonempty of pure dimension \(\beta\),
and the series with no base point at a node are dense.
\end{seriesprop}

\begin{proof}
If \(d<a-1\), even the normalization has too few sections.
Otherwise compactify the gluing parameters in
\(\operatorname{Gr}(a,P_d)\times(\mathbb P^1)^N\).
At the \(i\)-th pair impose
\[
        (x_i\ell_i+y_i m_i)|_{\Lambda}=0,\qquad [x_i:y_i]\in\mathbb P^1,
\]
where \(\ell_i,m_i\) are the two evaluations in fixed frames.
The open locus where every \(x_i y_i\ne0\) parametrizes the desired
series, since the pullback line bundle is \(\mathcal O(d)\) and
its scalar automorphisms do not change the gluing parameters.
The ambient space has dimension \(a(d-a+1)+N\). There are \(aN\)
local equations, so each component has dimension at least \(\beta\).

First bound the dimension where all evaluation rows are nonzero.
The plane determines the gluing parameters. The map
\(\Lambda\mapsto[\mathcal W_\rho(\Lambda)]\) to the projective space
of polynomials of degree at most \(a(d-a+1)\) is finite and onto.
Its coordinates are linear in the Pl\"ucker coordinates with no
common zero. The pullback of \(\mathcal O(1)\) is ample, so no
fiber contains a curve. Properness gives finiteness, and equality
of dimensions gives surjectivity. Finiteness alone suffices here.
Divisibility by the fixed product in Lemma~\ref{thm:7}
imposes \((a-1)N\) independent linear conditions on the polynomial
or forces it to be zero. This gives the upper bound \(\beta\),
even for repeated roots, without a separability hypothesis.

Suppose exactly one row vanishes at \(b\) pairs and both vanish at
\(t\) pairs. A single zero row forces a boundary parameter, whereas
two leave a free \(\mathbb P^1\). Divide by the \(b+2t\) fixed
linear factors. The remaining evaluations change by nonzero scalars.
If the new degree is below \(a-1\) the stratum is empty. Otherwise
its dimension is at most
\[
 a(d-b-2t-a+1)-(a-1)(N-b-t)+t=\beta-b-at .
\]
There are finitely many such patterns. Thus every component meets
the open set with no zero row, inside the gluing torus. If nonempty,
the incidence is of pure dimension \(\beta\). In fact the equations
have the expected codimension in a smooth ambient space, so it is
locally a complete intersection.

It remains to prove existence for \(\beta\ge0\). Vary the \(N\)
pairs of linear functionals on \(P_d\) freely. The compactified
incidence projects properly to this affine space. To show that
its image contains an open set, fix a splitting \(P_d=\Lambda\oplus M\)
and a basis \(e_1,\ldots,e_a\) of \(\Lambda\). Let \(c(i)\) cycle
through \(1,\ldots,a\), choose \(\ell_i=e_{c(i)}^\vee\) extended
by zero on \(M\), and take \(m_i\) general in \(M^\vee\), zero
on \(\Lambda\). At \([x_i:y_i]=[0:1]\) the derivatives in \(x_i\)
supply the \(c(i)\)-th equations. The other derivatives on a
tangent vector \(T:\Lambda\to M\) are
\[
                    m_i(T e_j),\qquad j\ne c(i).
\]
For fixed \(j\) these involve only \(Te_j\). Their number is at most
\(N-\lfloor N/a\rfloor=\lceil(a-1)N/a\rceil\le d+1-a=\dim M\).
Independence for the different \(j\) imposes finitely many nonempty
open conditions on the \(m_i\), which hold simultaneously by
irreducibility. The projection is smooth here by the relative
Jacobian criterion. Its closed image contains an open set and hence
the entire parameter space. Although our point lies on the boundary
when \(N>0\), the strict dimension drop above gives an interior
point for the prescribed evaluations.
\end{proof}

\subsection{The Clifford index in both parities}\label{sec:clifford}

Fix \(g\ge3\) and an algebraically closed field. For this subsection
alone take \(\rho\) of order greater than \(g\), for instance a primitive
root of prime order greater than both \(g\) and the characteristic. We use a
smoothing of \(X\) whose generic fiber represents the generic point of
\(\mathcal M_g\) over this field. Indeed, by the moduli facts in
Section~5, an integral component through \(X\) of a regular \'etale
chart has open image in the irreducible stack. Blow up the point
above \(X\) and take the DVR at the generic point of the exceptional
divisor. This may extend the residue field.

For a contributing bundle on the smooth geometric generic fiber,
exchange \(L\) and \(\omega L^{-1}\) if necessary, preserving the
Clifford value and the product of the section dimensions, to have
\(\delta=\deg L\le g-1\). With \(a=h^0(L)\), Riemann--Roch gives
\(b=h^0(\omega L^{-1})=g-\delta+a-1\). Lemma~\ref{thm:7} gives
\(ab\le g\). A single dense open suffices for all such bundles. The
closed loci in the proof of the lemma with \(a(g-\delta+a-1)>g\)
miss the generic point, and only finitely many need be removed since
\(0\le\delta\le g-1\) and \(a\le\delta+1\).

\emph{The opposite bound.} The zero count bounds the degree from
below. To attain the bound on the general curve we will deform
a pencil on \(X\). Set
\[
   m=\lfloor(g+3)/2\rfloor,\qquad \epsilon=2m-2-g\in\{0,1\}.
\]
The proposition with \(N=g,\ d=m,\ a=2\) gives a space of
pencils of dimension \(\epsilon\), including one with no base
point at a node. No degree-\(m\) bundle can have three independent
sections, as their two-planes alone would give a surface of pencils.
Since each node excludes just one member of our pencil, we may take
a divisor \(E\) in the smooth locus with \(h^0(\mathcal O_X(E))=2\).

It suffices to find one more dimension in the total incidence than
on the special fiber, since then a component must dominate the trait.
Order the points of \(E\) and vary them in the relative smooth locus,
allowing repetitions. The parameter space is regular of dimension
\(m+1\) at this tuple. The varying sum \(E'\) is finite flat of
degree \(m\), even on the diagonals. Indeed, adding a graph \(G\)
to a divisor \(D\) adds the kernel \(\mathcal O_G(-D)\) in the
surjection \(\mathcal O_{D+G}\to\mathcal O_D\). Thus evaluation of
the relative dualizing sheaf along \(E'\) is a map of bundles of ranks
\(g\) and \(m\) by duality and base change. On each fiber Riemann--Roch gives
\[
       h^0(\mathcal O(E'))=m+1-\operatorname{rank}(\mathrm{ev}_{E'}).
\]
The rank is \(m-1\) at \(E\). After splitting off an invertible block of
this size, the \(g-m+1\) remaining entries cut out the locus of rank at
most \(m-1\). Its local dimension is at least \(2m-g=\epsilon+2\).
On the special fiber every such divisor is a member of a pencil
as above. The choice of a member adds one parameter, and each
divisor has finitely many orderings. Thus the special fiber has
dimension at most \(\epsilon+1\).
A component through \(E\) must dominate the base. This proves existence
on the geometric generic fiber, hence on every smooth curve by the
closedness in the proof of Lemma~\ref{thm:7}.

For \(g\ge4\) the pencil has at least \(g+1-m\ge2\) residual sections,
giving Clifford index at most \(m-2=\lfloor(g-1)/2\rfloor\). In genus
three \(ab\le3\) excludes any contributing bundle on the general curve,
whose Clifford index is then one by convention.

\section{The syzygy divisor on the integral locus}

The stable-curve stack is smooth over \(\mathbb Z\), with geometrically
irreducible fibers and independent smoothing parameters at the nodes
\cite[Proposition~1.5 and its sequel, \S3, Theorem~5.2]{DM}.
Geometric integrality is open in these proper flat families. In each
geometric fiber of \(\mathcal I_g\) the one-node locus is irreducible,
being dominated by the stack of smooth curves of genus \(g-1\) with
two distinct marked points. Smoothing all but one node puts every
singular integral curve in its closure. Thus there is just one boundary
divisor. For related determinants see Aprodu's restriction map for
stable curves with very ample dualizing sheaf \cite[Propositions~5 and~7]{A}
and Deopurkar's construction for ribbons
\cite[\href{https://arxiv.org/pdf/1510.07755v2}{\S3, Proposition~3.1}]{De}.

On smooth complex curves of genus \(2k+1\ge5\) we use the implication
\[
 K_{k,1}(C,\omega_C)\ne0\quad\Longrightarrow\quad
 W^1_{k+1}(C)\ne\varnothing ,
\]
where \(W^1_l(C)\) parametrizes degree-\(l\) line bundles with at least
two sections. Voisin proves the generic vanishing
\cite[equation~(1) and Theorem~4]{V}. With this hypothesis the proof
of \cite[Theorem~6.2]{HR} identifies the jumping locus with the
Hurwitz divisor. Aprodu states the implication in this form
\cite[Theorem~1]{A}. The order along the divisor will require a
comparison of maps.
The same implication in genus three follows from the plane quartic
model of a nonhyperelliptic curve, since \(K_{1,1}\) consists of
quadrics through the canonical image.
One can raise the degree of a smaller pencil to \(k+1\) by adding
smooth points as base points. The implication holds over every
algebraically closed field of characteristic zero.
Indeed, descend the curve to a finitely generated extension of
\(\mathbb Q\) and embed that extension in \(\mathbb C\).
The ranks of the Koszul differentials are unchanged by field extension.
Geometric nonemptiness of the finite-type scheme \(W^1_{k+1}\) is likewise
unchanged, and a point exists over a finite extension of the field of
definition. This applies in particular at geometric generic points of
horizontal divisors.

\begin{lemma}\label{thm:8}
On \(\mathcal I_{2k+1}\), vanishing of \(K_{k,1}\) is the nonvanishing of one
determinant between vector bundles of the same rank, compatible with base
change.
\end{lemma}

\begin{proof}
The canonical bundle is generated. This is standard for smooth curves. On an integral
nodal curve, ordinary differentials on the normalization suffice at smooth points if
the normalization has positive genus. On a rational normalization
a differential with two simple poles has no zeros. At a node take
a differential with opposite nonzero
residues on the two branches and regular elsewhere, which exists by the residue exact
sequence or Riemann--Roch. Let \(M=\ker(V\otimes\mathcal O_C\to\omega_C)\). Serre
duality applies since nodes are Gorenstein. Exterior powers of the evaluation sequence give
\[
 K_{i,j}=\ker\big[H^1(\textstyle\bigwedge^{i+1}M\otimes\omega_C^{j-1})
        \to\bigwedge^{i+1}V\otimes H^1(\omega_C^{j-1})\big].
\]
Using \(\operatorname{rank}M=g-1\) and \(\det M\simeq\omega_C^{-1}\) up to a constant
line, the dual map for \(j=2\) is exterior comultiplication into the
space of linear cycles at index \(g-2-i\). Thus \(K_{i,2}^\vee\)
is \(K_{g-2-i,1}\) up to a line. For \(j\ge3\) and \(0\le i<g-2\)
the dual of the first space is \(H^0((\bigwedge^{g-2-i} M)\otimes\omega_C^{3-j})\) up
to a line, hence zero. At \(j=3\) a constant alternating tensor killed by contraction
with every canonical evaluation is zero since those evaluations span the dual. For
\(j>3\) use negative degree.

In families \(R_0,R_1,\ldots\) are locally free and commute with base change by
connectedness, duality and Riemann--Roch, with ranks \(1,g,(2j-1)(g-1)\) for
\(j=0,1,j\ge2\), respectively. Now set \(g=2k+1\). Write the strand of total degree
\(k+1\) as \(E_j=\bigwedge^{k+1-j}V\otimes R_j\), with differential
\(d_j\colon E_j\to E_{j+1}\). Fiberwise exactness at \(j\ge3\)
allows us to split the strand locally from the right. At each step
Nakayama's lemma gives a surjection onto a locally free kernel.
Thus \(\ker d_2\) commutes with base change, also when \(k=1\)
and \(d_2=0\). The leftmost arrow splits locally as well. We obtain
\[
                    \Delta\colon\coker d_0\longrightarrow\ker d_2,\qquad [x]\longmapsto d_1(x).
\]
Its fiber kernel and cokernel are \(K_{k,1}\) and \(K_{k-1,2}\), dual up to a line.
The ranks therefore agree. These splittings compute the kernel of
the induced map after any base change, even where the fiber dimension
jumps and formation of \(\ker\Delta\) need not commute with base change.
\end{proof}

\subsection{Pencils on partial normalizations}

A limit of pencils will give one inclusion in the description of the
horizontal support. For the other we construct a syzygy from a pencil
and lift a map to characteristic zero while retaining the nodes.

\emph{The scroll cycle.}
Let \(Y\to C\) normalize \(s\) nodes of an integral stable curve
of genus \(2k+1\). For \(i\ge1\) there is an injection
\(K_{i,1}(Y,\omega_Y)\hookrightarrow K_{i,1}(C,\omega_C)\).
Indeed canonical forms on \(Y\) are canonical forms on \(C\)
with zero residues at the normalized nodes. Products also inject,
as can be checked on the common smooth open. A vector-space
retraction on linear forms induces a retraction on exterior
comultiplications, so a cycle from \(Y\) that is a boundary on
\(C\) was already a boundary on \(Y\).

Take a pencil \(u,v\) in a line bundle \(L\) on \(Y\) of degree at
most \(k+1-s\). Since \(Y\) has genus \(2k+1-s\),
Riemann--Roch gives at least \(k+1\) independent sections \(t_0,\ldots,t_k\) of \(\omega_Y
L^{-1}\). The \(x_i=u t_i\) are independent by integrality. Put
\(y_i=v t_i\), \(V_Y=H^0(Y,\omega_Y)\) and \(E=\langle x_i\rangle\). The
scroll cycle is
\[
    \sum_{i=0}^k(-1)^i
      (x_0\wedge\cdots\wedge\widehat{x_i}\wedge\cdots\wedge x_k)
          \otimes y_i.
\]
The products \(x_i y_j=x_j y_i\) give cancellation in pairs. Some \(y_i\) lies outside
\(E\), since otherwise multiplication by the nonconstant rational function \(v/u\)
would preserve a nonzero finite-dimensional space of rational sections and would have
an eigenvector. A boundary with exterior factor in \(\bigwedge^k E\) has its last
factor in \(E\) as well. Indeed, in a basis extending one of \(E\), every exterior
monomial of length \(k+1\) involving a vector outside \(E\) has a term still involving
such a vector in the exterior factor after comultiplication. This term determines its
original monomial uniquely. Within \(\bigwedge^k E\otimes V_Y\),
projection of the last factor modulo \(E\) thus kills the boundaries
but leaves our cycle nonzero.

In fact, writing \(r=h^0(Y,\omega_Y L^{-1})\), the scroll bound is
\[
       \dim K_{i,1}(C,\omega_C)\ge i\binom r{i+1}
       \qquad (1\le i<r),
\]
in particular at least \(k\) for \(i=k\). Compare the scroll of a
minimal pencil on a general \(d\)-gonal curve
\cite[\href{https://arxiv.org/pdf/1610.04424v3}{Introduction, (3)}]{FK}.
For clarity we derive the two-row resolution of Eagon and
Northcott \cite[p.~188]{EN} in this setting.

Take a basis of the \(r\) residual sections. In
\(S=\operatorname{Sym}V_Y\) each nonzero combination of the rows
\((x_j),(y_j)\) consists of \(r\) independent linear forms.
Thus the incidence \(s x_j+t y_j=0\) in
\(\mathbb P^1_{[s:t]}\times V_Y^\vee\) has codimension \(r\),
and its image has codimension at least \(r-1\), the expected grade
of the maximal minors. Resolve the incidence by its Koszul complex
and project to \(V_Y^\vee\). Besides \(S\) in degree zero, the
only terms after taking cohomology on the line are
\[
 H^1(\mathbb P^1,\mathcal O(-i-1))\otimes
 \textstyle\bigwedge^{i+1}\mathbb F^r\otimes S(-i-1)
 \qquad(1\le i<r)
\]
in homological degree \(i\), where \(\mathbb F\) is the field.
The only possible higher differential goes from the first of these
terms to \(S\). For a pair of columns \(j,l\), the Koszul image
of the cocycle \((e_j\wedge e_l)/(st)\) splits on the two charts as
\((x_j e_l-x_l e_j)/t+(y_j e_l-y_l e_j)/s\).
Applying the differential again on either chart gives
\(x_j y_l-x_l y_j\) up to sign. Since the incidence sheaf is in
degree zero, its derived direct image has no negative cohomology.
Thus the resulting complex resolves the quotient by the minors.
It is minimal by the shifts. The quotient maps to the canonical
ring of \(Y\), isomorphically in degrees zero and one. Linear cycles
survive and boundaries are unchanged. Since \(h^1(\mathcal O(-i-1))=i\),
the injection from \(Y\) gives the asserted bound.

\emph{Lifting the pencil locus.}
Suppose \(C\in\mathcal P_{k+1}\) over an algebraically closed
field of characteristic \(p\). Choose a partial normalization
\(Y\) and pencil as above. On the full normalization \(D\) cancel the common divisor of the two sections pulled back from \(Y\).
At each retained node the resulting map to \(\mathbb P^1\) identifies
the two branches unless both original sections vanished at the node.
Release the \(t\) base nodes of this kind. Their branches contribute
at least \(2t\) to the common divisor, whereas the degree bound
decreases by only \(t\). Updating \(s\) to count the released nodes,
we still have degree at most \(k+1-s\). If the map is
inseparable, take successive \(p\)-th roots of its rational function
until it is separable. This preserves all remaining equalities of
values and can only decrease the degree. Here we use that over a
perfect field the kernel of the differential on a one-variable
function field is the subfield of \(p\)-th powers.

Write \(f:D\to\mathbb P^1\) for this separable map. We may lift
\(D\) and \(f\) together over the Witt ring, allowing the branch
locus to vary. To see this, embed \(D\) by a sufficiently positive
line bundle as \(j:D\hookrightarrow\mathbb P^r\), with
\(H^1(j^*\mathcal O(1))=0\). The normal bundle of \((j,f)\) fits
in the exact sequence
\[
 0\longrightarrow j^*T_{\mathbb P^r}\longrightarrow N_{(j,f)}
   \longrightarrow\coker(T_D\xrightarrow{df} f^*T_{\mathbb P^1})
   \longrightarrow0 .
\]
Indeed \(df\) is generically nonzero, hence injective as a map of
line bundles with torsion cokernel, even at wild ramification.
The restricted Euler sequence gives \(H^1(j^*T_{\mathbb P^r})=0\)
and hence \(H^1(N_{(j,f)})=0\). Thus the
relative Hilbert scheme of \(\mathbb P^r\times\mathbb P^1\) over
the Witt ring is smooth at the embedded curve. In the embedded
lifting criterion, local regular equations lift over a small
extension and their differences on overlaps give the obstruction
in \(H^1(N_{(j,f)})\) tensored with the extension ideal.
Henselian lifting and projection to the second factor give the
asserted lift. The family is smooth by properness and openness of
smoothness, with geometrically connected fibers by semicontinuity
of \(h^0(\mathcal O)\). The degree stays constant.

The lifted map is finite flat. It is proper with finite fibers on
both curves, and flatness follows from the fiberwise criterion
since each fiber map is finite flat between smooth curves.
For each retained pair, lift its common value to a section of
\(\mathbb P^1\). Both marked points lift over that section after
a finite extension of the DVR. For each special point of the
finite flat inverse image choose a dominating component through it,
normalize its reduction and localize above that point. The base is
complete, so we may take a common finite extension. Lift released
pairs freely by smoothness. The sections are disjoint by reduction.
Pinching each pair gives a nodal lift of \(C\), locally with completed
ring \(A[[u,v]]/(uv)\) over the extended ring \(A\). The difference
of the two values has free target \(A\) and is surjective, so the
gluing commutes with base change. After normalizing the \(s\) released
nodes on its generic fiber, the map descends across the other
nodes and supplies a pencil of degree at most \(k+1-s\).
The scroll cycle therefore forces the determinant to vanish on
this lift. We need neither a lift of the original line bundle
nor a smoothing of its map.

\subsection{Proof of the support theorem}
\begin{proof}[Proof of Theorem~\ref{thm:1}]
Work over \(\mathbb Z_{(p)}\). Smoothness makes \(\mathcal I_g\)
regular and flat. Every component dominates the base, and the
generic fiber is irreducible. On the characteristic-zero lift
of the dilation curve \(X\) of Section~4, the system remains
base-point-free by properness. Thus \(K_{k,1}=0\) there by
Proposition~\ref{thm:5}, Lemma~\ref{thm:6} and the fraction-field
part of Theorem~\ref{thm:3}. In particular \(\det\Delta\) cuts out
an effective Cartier divisor.

\emph{Excluding horizontal components through \(X\).}
A horizontal prime generically in the boundary would contain the
whole boundary in characteristic zero, including the lifted curve.
Its nonzero determinant rules this out. We must still exclude
horizontal primes whose generic curves are smooth.

Each such curve carries a pencil of degree at most \(k+1\) after
finite extension by the characteristic-zero implication above.
To specialize it to a nongeneric point of the closure, localize
an integral branch on an \'etale chart at that point. In dimension
one localize the normalization over the closed point. In higher
dimension take the local ring at the generic point of an exceptional
divisor of the normalized blowup of the closed point. Excellence
gives a DVR with the prescribed images. We allow extensions of
both fields. At \(X\) this would contradict Lemma~\ref{thm:7},
whose evaluation argument persists under residue field extension.

At any other special point of a horizontal prime we use only the
chain construction in the proof of Lemma~\ref{thm:7}. It gives a
pencil on a partial normalization, losing one degree for each
released node. Existence
descends to the geometric point in question, since the bundles
and planes of sections of fixed degree on each partial normalization
are parametrized by a scheme of finite type. Thus such
points lie in \(\mathcal P_{k+1}\). Conversely, the nodal lift of
Section~5.1 at a point of \(\mathcal P_{k+1}\) has zero determinant
on its characteristic-zero fiber. The point therefore lies in a
horizontal closure. This proves both inclusions without assuming
anything about the vertical order.

\emph{Measuring the vertical order.}
Let \(\nu\) be the multiplicity of the irreducible special fiber.
In a regular local ring \(R\) of an \'etale chart at a special point,
\(R/(p)\) is regular local and integral. Hence \((p)\) is prime, and
successive division in \(R\) gives \(\det\Delta=p^\nu u\) in a local
frame, with \(u\notin(p)\). If \(u\) is a nonunit, a minimal prime
over it has height one and cannot contain \(p\). It gives a horizontal
branch. Thus \(u\) is a unit at \(X\). The quotients by \(p^\nu\)
glue to a section cutting out the horizontal divisor, with special-fiber
zero set \(\mathcal P_{k+1}\).

We can now read \(\nu\) on a single unramified trait. Take for \(A\)
the Witt ring of the ground field of \(X\). Choose a point of the
chart over \(X\) and lift it along the Witt family by \'etaleness
and the henselian property. Since \(p\) is a uniformizer and \(u\)
pulls back to a unit, the order on this trait is exactly \(\nu\).
Over each \(A/p^b A\) the splittings in Lemma~\ref{thm:8}
identify the middle homology with the kernel of the induced map.
Lemma~\ref{thm:6} and Proposition~\ref{thm:5} identify this kernel
with that of \(\Phi_{W_{B_\rho},q}\) over the same quotient.
For a generically invertible matrix with elementary-divisor
valuations \(\lambda_i\), the length of its kernel modulo \(p^b\) is
\[
 \sum_i\min\{b,\lambda_i\}.
\]
For \(b\) larger than the valuations of both maps this gives
\(\nu=v_p(\det\Phi_{W_{B_\rho},q})=L(q,p)\), regardless of the
numbers of unit entries. Theorem~\ref{thm:3} makes this order
positive precisely when \eqref{eq:1} fails. Then the entire special
fiber has a syzygy. Otherwise the support is the pencil locus, and
smoothing \(X\) gives generic vanishing by openness.

\emph{Horizontal multiplicity.}
For \(g\ge5\), write \(K=k+1\), so that \(g=2K-1\) in the
notation of Hirschowitz and Ramanan. On the automorphism-free
open their restriction determinant has rational divisor class
\((K-1)c\), where \(c\) is the class of the reduced \(K\)-gonal
divisor \cite[Proposition~3.1]{HR}. At its general point the
kernel has dimension at least \(K-1\), forcing order at least
\(K-1\) by splitting off a unit block. The effective remainder
has rational class zero and hence vanishes on this open
\cite[\S3, Lemma~6.1, and proof of Theorem~6.2, pp.~151--152]{HR}. This gives order
exactly \(K-1=k\) for their map.
On the open set of curves without automorphisms use the canonical
embedding in \(\mathbb P(V^\vee)\) (lines convention) and let \(M_P\)
be the kernel of evaluation on this projective space. The bundle
restricted in \cite{HR} is
\[
 (\textstyle\bigwedge^{k+1}M_P^\vee)(1)
       \simeq(\textstyle\bigwedge^{k-1} M_P)(2)\otimes(\det V)^\vee ,
\]
since \(\det M_P=\det V\otimes\mathcal O(-1)\). Up to the common
line, its sections on the curve give the cycles \(\ker d_2\) in
\(\bigwedge^{k-1}V\otimes R_2\) by evaluation. On projective space
the polynomial Koszul complex in degree \(k+1\) identifies the
corresponding cycles with \(\coker d_0\). Restriction takes a
polynomial product to its product on the curve, hence induces
\(d_1\). These identifications are relative, and the common line
cancels from the determinant because the ranks agree. The omitted
automorphism locus has codimension at least two \cite[p.~152]{HR},
also on the stack since the stabilizers are finite.

In genus three \(\Delta\) is multiplication
\(S^2 V\to H^0(\omega_C^2)\). Every smooth hyperelliptic curve
in characteristic zero is a double cover of a plane conic \(Q=0\),
branched in a divisor cut out by a quartic \(F\). Indeed quartics
restrict onto binary octics on the conic. In weighted projective
space with three variables of weight one and \(y\) of weight two,
consider the family
\[
                   Q=t y,\qquad y^2=F .
\]
The central fiber avoids the vertex, and the two equations have
independent differentials there along the curve. Properness and
the Jacobian criterion give a smooth family near \(t=0\).
Adjunction gives \(\mathcal O(1)\) as the canonical bundle.
The weight-one coordinates form a basis. Five quadrics complementary
to \(Q\), together with \(y\), give a basis in degree two on the
double cover and hence nearby. The last column is \(Q\mapsto ty\),
so the determinant has order one. At a general point of each
hyperelliptic component the order on this trait is at least the
coefficient of that component. Its coefficient is therefore one.

The boundary contributes no further horizontal prime. Taking
closures gives the divisor formula by regularity. On the special fiber of this closure we claim only the support.
\end{proof}

\subsection{Nullity and length}
For \((q,p)=(4,2)\) the dilation example in Section~7 has nullity
\(28\) and length \(46\). The difference between the kernel lengths
modulo \(p^b\) and \(p^{b-1}\) counts valuations at least \(b\),
with initial length zero. Thus the comparison recovers every
positive elementary-divisor valuation on this lift. How much of
this information persists on the general smooth curve?

\emph{Off the horizontal divisor.}
Let \(\mathcal U=\mathcal I_g\setminus\overline{\mathcal H}_{k+1}\)
over \(\mathbb Z_{(p)}\), and write \(L=L(q,p)\). On its special
fiber every curve satisfies
\[
                        \dim K_{k,1}\le L .
\]
Indeed, in a regular local chart split off a maximal invertible
block of \(\Delta\). If the remaining square has size \(z\), its
entries lie in the maximal ideal, so its determinant has order at
least \(z\). But the determinant is a unit times \(p^L\), of order
exactly \(L\) since \(p\) is a regular parameter.

Equality on the general smooth curve in characteristic \(p\) is equivalent to
\(p\,\coker\Delta=0\) on \(\mathcal U\). Indeed \(X\) lies in
\(\mathcal U\), so the generic point of the special fiber does too.
Generic equality forces equality throughout this open fiber by
semicontinuity and the bound. Wherever the chosen minor is a unit,
the remaining block then vanishes modulo \(p\) by reducedness.
Dividing it by \(p\) gives an invertible matrix by the
determinant formula. Hence the cokernel is the pushforward of a
rank-\(L\) vector bundle on the special fiber of \(\mathcal U\).
Conversely, if \(p\) kills the cokernel, each positive valuation at
the generic DVR is one, giving equality.

\emph{A parity constraint.}
For any integral stable curve \(C\) of genus \(2k+1\), \(k\ge2\),
if \(k\) is even or the characteristic is two, then
\[
 \dim K_{k,1}(C,\omega_C)\equiv
 (2k-1)\binom{2k-1}{k}-\binom{2k-1}{k+1}
 =\frac{k^2}{k+1}\binom{2k}{k}\pmod 2 .
\]
Choose a nonzero canonical form \(A\) and a form \(B\) avoiding its
finite zero set, possible by generation over an infinite field.
They form a regular sequence in the full section ring. Indeed \(A\)
is regular by integrality, and if \(Bf=At\), the fractions \(f/A\)
and \(t/B\) glue to a section of one degree lower. Taking their
Koszul homology first reduces the calculation to
\(S=R/(A,B)\) on \(D=S_1\) of dimension \(2k-1\).
Multiplication identifies \(S_2\) with \(D^\vee\) after fixing
\(S_3\simeq\mathbb F\), the ground field. In fact the connecting maps of
\[
 0\to\omega_C^{j-2}\to(\omega_C^{j-1})^{\oplus2}
                       \xrightarrow{(A,B)}\omega_C^j\to0
\]
identify \(S_2\) with the annihilator of \(A,B\) in \(H^1(\mathcal O_C)\)
and \(S_3\) with \(H^1(\omega_C)\), compatibly with multiplication.

Fix a volume form on \(D\). The middle differential now pairs
\(\bigwedge^k D\otimes D\) with itself by exterior product and
multiplication in \(S\). Interchanging the arguments gives the sign
\((-1)^{k+1}\), by applying the Koszul differential to the zero
exterior product of two \(k\)-vectors. Every basis tensor has
zero self-pairing since its wedge and any face have a common
factor. Thus in the indicated cases the form is alternating and
has even rank. The boundaries have dimension \(\binom{2k-1}{k+1}\)
by injectivity of exterior comultiplication. Subtraction gives the
congruence, whose right side is \(k^2\) times a Catalan number.
In particular the nullity is even for even \(k\).

At the first failure \(L(p,p)=\binom{2p}{p-2}\) by \eqref{eq:4}.
Thus for every integral stable curve of genus \(2p+3\) in characteristic \(p\)
outside \(\mathcal P_{p+2}\), Theorem~\ref{thm:1} and the bounds above give
\[
  \dim K_{p+1,1}=
   1\quad(p=2),\qquad
  2\le\dim K_{p+1,1}\le\binom{2p}{p-2}\quad(p>2),
\]
with even dimension for \(p>2\). This includes the general smooth
curve, since the test curve lies outside the horizontal divisor.

For \(q=p\) the nonvanishing alone also follows from
Raicu and VandeBogert \cite[\href{https://arxiv.org/pdf/2306.14282v2}{Theorem~7.1(ii)}]{RV}. Their result
applies to the dilation system, since \(n=p+3\), \(m=2n-3\)
and resonance is zero. Nonvanishing in degree \(2p-2\) implies
nonvanishing in degree \(p\) by generation in degree zero.
Squareness transfers this to the kernel at \(X\).
Fraction-field invertibility and the exclusion of horizontal
branches already force positive vertical order, before the length
calculation. Proposition~\ref{thm:4} also gives the dimension at \(X\).

\section{Consequences for even genus and special curves}

An even genus \(2h\) admits two comparisons. From genus \(2h+1\)
we can normalize a node. The system from genus \(2h-1\) instead
controls a cokernel on a curve of genus \(2h\).

\begin{proposition}\label{thm:9}
In genus \(2h\ge4\) and characteristic \(p>0\), the generic vanishing
holds if \eqref{eq:1} holds for \(q=h-2\) or \(q=h-1\).
\end{proposition}

\begin{proof}
If \(q=h-1\) satisfies \eqref{eq:1}, normalize one node on the good
dilation curve of genus \(2h+1\). Section~5.1 injects the
\(K_{h,1}\) of the partial normalization into that of the original
curve. The former therefore vanishes, and smoothing gives the claim.

For the other comparison take a dilation curve of genus \(2h\)
with multiplier of order \(>h+1\). In \eqref{eq:11} set
\(i=h-1\) and \(d=h\), so \(\dim U=h+1\) and \(q=h-2\).
By \eqref{eq:12} and Lemma~\ref{thm:6} the kernel of
\(\Phi_{W_{B_\rho},h-1}\) computes \(K_{i,1}\) on this curve.
To identify the cokernel, subtract the target rank from the source
rank in \eqref{eq:3} at \(e=h-1\). The difference is
\[
              (2i+1)\binom{g-1}{i+1}
             -(i+2)\binom{g}{i+1}+\binom{g+1}{i+1}.
\]
It is also \(\dim K_{i,1}-\dim K_{i-1,2}\). Indeed the proof of
Lemma~\ref{thm:8} in either parity gives the Hilbert series
\((1+(g-2)z+(g-2)z^2+z^3)/(1-z)^2\) and vanishing for \(j\ge3\)
in this strand. Multiplying by \((1-z)^g\) and taking \((-1)^i\)
times the coefficient of \(z^{i+1}\) gives the displayed difference.
Rank-nullity and duality now give, on this dilation curve,
\[
 \dim\coker\Phi_{W_{B_\rho},h-1}=\dim K_{h-2,2}=\dim K_{h,1}.
\]
If \(q=h-2\) satisfies \eqref{eq:1}, Theorem~\ref{thm:3} gives
cokernel zero in degree \(h-2\). Generation in degree zero gives
the same in degree \(h-1\). Smoothing finishes the proof.
\end{proof}

In particular \(p\ge h-1\) suffices. The converse to
Proposition~\ref{thm:9} fails at \((g,p)=(10,3)\). Neither \(4\)
nor \(5\) has prime-to-\(3\) part below \(3\), but the example
in Section~8 gives generic vanishing.

For a fixed smooth curve, how many general pairs can we identify
before a pencil appears on a partial normalization? The answer
depends on the dimensions of the spaces of pencils. As in
\eqref{eq:1}, we require \(a,b\) to be integers.

\begin{theorem}[Linear growth]\label{thm:10}
Let \(C\) be a smooth curve of genus \(u\) and gonality \(d\ge3\) in characteristic \(p>0\), with \(u\ge 2d-2\). Suppose
\begin{equation}\label{eq:15}
  \dim W^1_{d+j}(C)\le j\quad(0\le j\le u-2d+2),
  \qquad u-d+1=b p^a,\quad a\ge0,\quad 1\le b<p,
\end{equation}
where \(W^1_l\) parametrizes line bundles of degree \(l\) with at least two sections.
Then \(K_{i,1}(C,\omega_C)=0\) for \(i\ge u-d+1\). In particular Green's predicted
vanishing holds.
\end{theorem}

\begin{proof}
We adapt Aprodu's characteristic-zero argument \cite[Theorem~2]{A}.
First pass from line bundles to pencils, keeping the chosen two-plane.
On the stratum \(h^0(L)=r+1\), remove \(r-1\) general ordered
points. By avoiding the base locus at each step we drop one section
at a time, leaving exactly two. Gonality gives \(j\ge r-1\).
Over a fixed resulting bundle there are only finitely many ordered additions
restoring \(r-1\) sections. Each addition must raise \(h^0\) by one, so by
Riemann--Roch its point belongs to the base locus of the residual series just before
the addition. That series has a section since the degrees in question are at most
\(u-d+2\le u-1\). The incidence of bundles with the ordered points has finite fibers over
\(W^1_{d+j-r+1}(C)\), of dimension at most \(j-r+1\). Subtracting
the \(r-1\) point parameters bounds the stratum by \(j-2(r-1)\).
Choosing a two-plane adds \(2(r-1)\).

Glue \(t=u-2d+3\ge1\) general pairs on \(C\). The resulting integral nodal curve has genus
\(2k+1\) with \(k=u-d+1\). By \eqref{eq:15} and Theorem~\ref{thm:1}, nonvanishing of
\(K_{k,1}\) on this nodal curve would give, after releasing \(s\)
nodes and pulling back to \(C\), a pencil of
degree at most \(k+1-s=d+\ell-1\) on \(C\), compatible with the \(\ell=t-s\) retained
pairs. If \(\ell=0\) the bound is \(d-1\), contradicting gonality.
Otherwise \(0\le\ell-1\le u-2d+2\). The finite union over the
allowed degrees gives dimension at most \(\ell-1\) for the pencils.
For a fixed pencil the determinant of evaluation on a variable
pair is not identically zero, since the ratio is nonconstant.
Even for an inseparable map, and allowing base points, the zero
set has dimension at most one. The retained pairs therefore give
incidence dimension at most \((\ell-1)+\ell\). The other \(s\)
pairs are free, bringing the bound to \(2\ell-1+2s=2t-1<2t\).
There are only finitely many retained subsets, so a general choice
avoids them simultaneously.

The injection in Section~5.1 gives \(K_{k,1}(C,\omega_C)=0\),
which propagates to higher indices. A minimal pencil has at least
\(u-d+1\ge2\) residual sections. Thus \(\Cliff(C)\le d-2\) and
the predicted range starts at or beyond \(u-d+1\).
Vanishing starts precisely at \(u-d+1\), since the scroll bound
of Section~5.1
gives \(\dim K_{u-d,1}\ge u-d\) in either parity.
\end{proof}

\emph{Higher-dimensional Clifford series.} More generally, take any integer \(3\le
D\le\gon(C)\) with \(u\ge 2D-2\), and impose \eqref{eq:15} with \(D\) in place of
\(d\). Then the same argument gives \(K_{i,1}=0\) for \(i\ge u-D+1\). Indeed the only
uses of gonality up to that vanishing were the lower bound on the degree after
removing points and the exclusion of degree \(D-1\) when all pairs are released. For
\(D=c+2\) and Clifford index \(c\), the same hypotheses on \(u\),
growth and the digits yield Green's predicted range, even if
\(\gon(C)=c+3\). In that case \(\dim W^1_{c+3}=1\) is allowed
whenever this degree is tested. The argument then gives no
degree-\(D\) pencil or assertion of sharpness.

For \(u=10,d=6\) only \(j=0\) is tested, requiring
\(\dim W^1_6(C)=0\). Each characteristic-zero \(E_6\)-cover in
the family of Aprodu, Farkas and Park has \(\dim W^1_6(C)=1\)
\cite[Proposition~2.3]{AFP}. The general member has gonality
six, Clifford index four and \(K_{3,2}\ne0\)
\cite[Theorem~1.1 and Introduction]{AFP}. By duality this is
nonvanishing of \(K_{5,1}\), precisely the index in question.

\section{Three models for the critical group}

In genus ten and characteristic three the dilation curve has one
critical syzygy. Changing a single branch removes it. To see what
depends on the model, put \(h=\lfloor g/2\rfloor\), \(d=h+1\) and
\(e=g-2-h\). We compare \(K_{h,1}\) for the dilation curve (N),
the reduced tangent surface in \(\mathbb P^g\) (T) and a canonical
ribbon cut on the balanced K3 carpet (R). On the ruling surface
of N and on the carpet, passage to a regular linear section
preserves the Betti numbers.

Since \(d+e=g-1\), the smaller matrix for a nullity \(z\) has
\[
          M_g=(2h+1)\binom{g-1}{e}\quad\text{columns and rank } M_g-z.
\]
The original map \(\bigwedge^h V\otimes V\to\bigwedge^{h-1}V\otimes R_2\) has rank
\begin{equation}\label{eq:16}
            v\binom vh-\binom v{h+1}-z,
\end{equation}
by injectivity at the left end. Here \(v=g\) for a curve, including
the ribbon, and \(v=g+1\) for a surface. Thus the unreduced ranks
change upon taking a section. Each group of four columns below gives
nullities \(z\) in characteristics \(2,3,5,7\), respectively.
\par\nobreak\medskip
\begingroup\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rr@{\hskip 1.4em}rrrr@{\hskip 1.4em}rrrr@{\hskip 1.4em}rrrr@{}}
\toprule
 & & \multicolumn{4}{c}{Nodal curve (N)} & \multicolumn{4}{c}{Tangent surface (T)} & \multicolumn{4}{c}{Ribbon (R)}\\
\cmidrule(r){3-6}\cmidrule(lr){7-10}\cmidrule(l){11-14}
\(g\) & \(M_g\) & 2 & 3 & 5 & 7 & 2 & 3 & 5 & 7 & 2 & 3 & 5 & 7 \\
\midrule
5 & 20 & 0 & 0 & 0 & 0 & 8 & 2 & 0 & 0 & 0 & 0 & 0 & 0 \\
6 & 35 & 0 & 0 & 0 & 0 & 15 & 3 & 0 & 0 & 0 & 0 & 0 & 0 \\
7 & 105 & 1 & 0 & 0 & 0 & 45 & 15 & 0 & 0 & 3 & 0 & 0 & 0 \\
8 & 189 & 0 & 0 & 0 & 0 & 84 & 24 & 0 & 0 & 4 & 0 & 0 & 0 \\
9 & 504 & 0 & 6 & 0 & 0 & 224 & 84 & 4 & 0 & 24 & 6 & 0 & 0 \\
10 & 924 & 0 & 1 & 0 & 0 & 420 & 140 & 5 & 0 & 35 & 1 & 0 & 0 \\
11 & 2310 & 28 & 10 & 0 & 0 & 1050 & 420 & 35 & 0 & 140 & 14 & 0 & 0 \\
12 & 4290 & 7 & 0 & 0 & 0 & 1980 & 720 & 48 & 0 & 216 & 6 & 0 & 0 \\
13 & 10296 & 64 & 0 & 120 & 0 & 4752 & 1980 & 274 & 6 & 720 & 48 & 120 & 0 \\
14 & 19305 & 15 & 0 & 36 & 0 & 9009 & 3465 & 315 & 7 & 1155 & 63 & 36 & 0 \\
15 & 45045 & 315 & 390 & 315 & 0 & 21021 & 9009 & 1245 & 63 & 3465 & 642 & 315 & 0 \\
\bottomrule
\end{tabular}
\par\endgroup\medskip

For N in genera sixteen and seventeen the characteristic-two field
has degree six, with parameters \((p,r,b)=(2,6,3)\) as defined below,
to accommodate the branches. The other fields are unchanged.
Formula \eqref{eq:2} gives precisely the bad primes \(3,5,7\) in
genus seventeen. The entries at \(3,5\) in genus sixteen are upper
bounds for the generic nullity, improved in Section~8.
\par\nobreak\medskip
\begingroup\centering
\small
\setlength{\tabcolsep}{8pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(g\) & \(M_g\) & N at 2 & N at 3 & N at 5 & N at 7 \\
\midrule
16 & 85085 & 0 & 70 & 105 & 0 \\
17 & 194480 & 0 & 708 & 700 & 2002 \\
\bottomrule
\end{tabular}
\par\endgroup\medskip

At \((17,7)\) the additional N matrix has 194480 columns, rank 192478 and kernel
dimension 2002. At the four first failing genera \(7,9,13,17\) for the respective
primes \(2,3,5,7\), the N dimensions \(1,6,120,2002\) agree with
Proposition~\ref{thm:4}.

\subsection{Models, signs and fields}

In the basis \(u_0,\ldots,u_d\) dual to the monomials of \(P_d\),
the column with label \(1\le s\le2d-1\) has weight \(s\) and image
\begin{equation}\label{eq:17}
              \sum_{i<j,\ i+j=s}c_{ij}\,u_i\wedge u_j.
\end{equation}
Tensoring with \(S^e U\) and applying the exterior-square map of
\eqref{eq:3} preserves total weight, the sum of indices with
multiplicity. In characteristic two the T calculation retains even
the zero labels. They do not form part of a basis of the image.
Reversal \(i\mapsto d-i\) pairs weights \(w\) and \(d(e+2)-w\)
up to invertible diagonal factors. For N the ratio of the reversed coefficient to the
original is \(\rho^{d-i-j}\). For T and R the coefficient depends only on \(j-i\). The
exterior sign under reversal is common. Thus it suffices to eliminate one block in
each reflected pair.

\paragraph{Equal length and different nullities.}
Take \(q=6\), \(p=2\), \(d=8\), and first set every \(c_{ij}=1\) in
\eqref{eq:17}. This system has no base point. For two polynomials
of distinct leading degrees \(i<j\) the pairing of their wedge with
column \(i+j\) is the product of their leading coefficients. Every
pencil admits such a basis after any field extension. For the matrix
with \(45045\) columns the nullities in weights \(1\) to \(15\) are
zero, and in weights \(16\) to \(32\) they are
\[
 1,\ 1,\ 2,\ 3,\ 5,\ 5,\ 7,\ 7,\ 10,\ 9,\ 12,\ 11,\ 15,\ 13,\ 17,\ 16,\ 21.
\]
Reflecting the binary calculation about weight \(32\), counted once,
gives nullity \(289\) and rank \(44756\). The dilation system
tabulated for genus fifteen has nullity \(315\)
over the same algebraic closure. Both have length \(390\) and
\(E=2\). Hence the numbers of elementary divisors of valuation two
on their unramified lifts are \(101\) and \(75\), respectively.
The first system is a Grassmannian example only. It gives no new
bound on smooth curves.

\paragraph{N.} For the dilation curve \(c_{ij}=\rho^j-\rho^i\)
after dropping a common unit denominator. In the first table the
field parameters \((p,r,b)\) are
\((2,5,5),(3,4,4),(5,3,7),(7,2,11)\).
Writing \(b=\sum b_i p^i\), take \(\rho\) to be the class of \(T\)
in \(\mathbb F_p[T]/(T^r-\sum b_iT^i)\). Its powers run through
the \(p^r-1\) nonzero elements, proving that the quotient is a
field and \(\rho\) primitive. The pairs are
\((\rho^{2j},\rho^{2j+1})\), \(0\le j<g\). The shortest orbit
has length \(31\), sufficient through genus fifteen. Restriction
of scalars multiplies ranks by \(r\), and extension to an algebraic
closure preserves them.

The direct calculation on the curve uses principal parts after
removing \(dz\). Each squared basis function has double poles at
its own branches. A column whose last index belongs to the wedge
has a unique double-pole row for that face, forcing its coefficient
in a cycle to vanish. No exterior boundary uses a repeated index.
For a mixed product the four simple-pole residues are
\(1/\prod_{v\ne u}(u-v)\) at the four branches \(u\) of the two
pairs. They determine the function since it vanishes at infinity.

\paragraph{T.} The tangent surface in odd characteristic uses the
diagonal conic and \(c_{ij}=j-i\) by \eqref{eq:11}. In characteristic
two the diagonal maps to a line in the symmetric square. The
reduced surface is the scroll defined by the minors with rows
\((z_0,\ldots,z_{g-2})\) and \((z_2,\ldots,z_g)\), with
\[
                   \dim K_{h,1}=h\binom{g-1}{h+1}.
\]
Indeed \(z_i=t^i(A+iB)\) parametrizes tangent lines on a dense chart, so in
characteristic two the even and odd coordinates form the two strings with common ratio
\(t^2\). This is a surface in \(\mathbb P^g\), so its minors
have the expected codimension \(g-2\). The two-row resolution
of Section~5.1 gives the formula.

The labeled matrix with \(c_{ij}=j-i\) has the same nullity
\cite[\href{https://arxiv.org/pdf/1810.11635v3}{Theorem~5.4 and \S5.9}]{AFPRW}. Its even labels vanish.
To test the odd columns over \(\operatorname{Sym}U\), specialize
\eqref{eq:3} to \(u_0=u_m=1\), all other variables zero, where
\(m\) is the largest odd integer at most \(d\). Each odd row \(j\)
selects label \(j\), and each even row \(i\) selects label \(m+i\).
Together these cover the odd labels, with just one overlap at \(m\).
A maximal minor is therefore nonzero. The kernel consists of the
\(d-1\) zero labels tensored with \(S^e U\), giving the displayed
dimension. This compares dimensions only. Together with the
odd-characteristic calculation of \cite[\href{https://arxiv.org/pdf/1810.11635v3}{Theorems~5.1--5.3}]{AFPRW},
the scroll case gives precisely \(2p\le g+1\) for critical
nonvanishing on T.

\paragraph{R.} For the ribbon calculation the conic is the double
line \(u^2=0\), where \(u=x+y\) and \(v=-xy\). The recurrence
for \((y^r-x^r)/(y-x)\) has coefficients \(u,v\). Modulo \(u^2\)
its values for \(r=2l+1,2l\) are \(v^l\) and \(lu v^{l-1}\).
Including the factor \((xy)^i\) and using powers of \(xy\),
possibly times \(u\), as a basis gives, for \(r=j-i\),
\[
             c_{ij}=\begin{cases}(-1)^l&r=2l+1,\\
                                    l(-1)^{l-1}&r=2l.
                     \end{cases}
\]
To see the carpet in this calculation, the recurrence
\(z_{j+2}=u z_{j+1}+v z_j\) gives
\[
 z_{2i}=v^i A+iuv^{i-1}B,\qquad
 z_{2i+1}=v^i B+iuv^i A .
\]
The term with index \(i=0\) and coefficient zero is omitted. Set
\(x_i=z_{2i},y_i=z_{2i+1}\). The pure \(x\)- and pure \(y\)-Hankel minors vanish, as
do
\(x_{i+2}y_j-2x_{i+1}y_{j+1}+x_i y_{j+2}\).
For \(a=\lfloor g/2\rfloor,\ b=g-1-a\), both at least two in the table, these are
the generators of the carpet \(X(a,b)\) in
\cite[\href{https://arxiv.org/pdf/1804.08011v1}{Theorem~3.2(1)}]{ES},
with parameters \((2,1)\). To check that they span the quadratic
relations, fix \(i+j\). The pure products of each type coincide.
The mixed products have constant term \(v^{i+j}AB\) and coefficient
of \(u\) equal to \(i v^{i+j-1}B^2+jv^{i+j}A^2\). Two consecutive
choices of \(i\) differ by a nonzero vector even in characteristic
two. Different sums cannot cancel these two monomials. Thus a
string of \(m\ge2\) mixed products has rank two, with its \(m-2\)
independent second differences spanning the relations. A singleton
has rank one. The constant terms separate the three types.

The carpet is arithmetically Gorenstein with trivial dualizing
sheaf \cite[\href{https://arxiv.org/pdf/1804.08011v1}{Theorem~3.2(4)}]{ES}. The section \(x_0+y_b=0\) has coefficients
on the scroll with disjoint zero sets, so it cuts a smooth rational
section \cite[\S6]{RS}. The hyperplane misses the generic point
of the support and is regular since the carpet has no embedded
primes. Its square-zero ideal restricts to a line bundle on the
section, giving a ribbon with canonical polarization by adjunction.

The direct surface calculations use \(t^i(A+\rho^i B)\),
\(t^i(A+iB)\) and the carpet recurrence, respectively. At fixed
index sum the \(A^2\) coefficient determines the \(B^2\) coefficient
for N and the \(AB\) coefficient for T. At even weight for R
the two pure constants determine the nilpotent coefficient.
This permits shorter product vectors in the direct matrices.
Inversion on the parameter line preserves the unordered pairs in
each family, including the double structure of the line \(x+y=0\).
It reverses \(z_i\) and \(z_{g-i}\), so the direct matrices also
have equal ranks in reflected weights.

\section{Additional nodal curves}

Changing the gluing pairs lowers several nullities in column N.
The first two numerical columns give dimensions on specified curves.
The last uses semicontinuity and, in genus fifteen, the parity
constraint of Section~5.3, where \(k=7\) and \(49\cdot429\) is odd.
\par\nobreak\medskip
\begingroup\centering
\small
\setlength{\tabcolsep}{9pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}crrl@{}}
\toprule
\((g,p)\) & Dilation & Other nodes & General smooth curve \\
\midrule
\((10,3)\) & 1 & 0 & vanishing \\
\((12,2)\) & 7 & 1 & dimension at most 1 \\
\((14,2)\) & 15 & 0 & vanishing \\
\((14,5)\) & 36 & 0 & vanishing \\
\((15,2)\) & 315 & 299 & odd dimension \(\le299\) \\
\bottomrule
\end{tabular}
\par\endgroup\medskip

At \((10,3)\) the branch list consists of the first twenty powers
starting with \(1\), except that \(\rho^{20}\) replaces \(1\) and
keeps its partner \(\rho\). The principal-parts matrix has nullity zero.

For the remaining cases reduce by two canonical sections \(A,B\)
without common zeros as in Section~5.3. This gives \(g-2\) linear
coordinates and degree-two dimension \(3g-3-(2g-1)=g-2\) in either
parity.

\paragraph{Orbits in characteristic two.}
The gluing is Frobenius-stable. Pair \(\theta^{2^i}\) with
\(\theta^{l\,2^i}\) for \(0\le i<g\), where \(\theta\) is the
class of the variable modulo a degree-\(g\) polynomial \(m\).
In the table, bit \(j\) of an integer gives its binary polynomial
coefficient of degree \(j\).
\par\nobreak\medskip
\begingroup\centering
\small
\setlength{\tabcolsep}{10pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(g\) & \(m\) & \(l\) & Mask of \(A\) & Mask of \(B\) \\
\midrule
12 & 4119 & 511 & 32 & 1 \\
14 & 16417 & 57 & 4 & 1 \\
15 & 32771 & 197 & 1 & 2 \\
\bottomrule
\end{tabular}
\par\endgroup\medskip

Frobenius iteration and gcds with \(x^{2^j}-x\) up to
\(\lfloor g/2\rfloor\) check irreducibility. The two orbits give
\(2g\) distinct branches. For these pairs \(u_i,v_i\) put
\[
    S_j=\sum_i u_i^j(u_i-v_i)\prod_{w\ne u_i,v_i}(t-w),
             \qquad 0\le j<g,
\]
where \(w\) ranges over all branches. These are canonical numerators by the residue
calculation. The factor \(u_i-v_i\) gives opposite unit residues
before weighting. Frobenius permutes the summands, and the Vandermonde
determinant proves independence. The masks select sums of the forms.
The gcd and leading degrees exclude common zeros, including at
infinity. Polynomial elimination checks both quotient dimensions,
and binary elimination gives the rank of the remaining differential.

\paragraph{A cyclic example in genus fourteen.}
In characteristic five let \(n=13\) and let \(\rho\) generate
\(\mathbb F_{25}^{\times}\), with \(\rho^2=3+\rho\)
(\(r=2,b=8\) in Section~7). Glue \(0\sim\infty\) and
\(\zeta\sim\rho\zeta\) for each geometric \(n\)-th root of unity.
Only the coefficients below need lie in \(\mathbb F_{25}\).
Put \(v=t^n,\ R=\rho^n,\ P=(v-1)(v-R)\). In the frame
\(dt/(tP)\) a canonical basis consists of \(P,v\) and
\[
 S_i=t^i(A_i v+B_i),\quad A_i=1-\rho^{n-i},\quad
 B_i=\rho^{n-i}-R,\qquad 1\le i<n .
\]
Indeed \(P\) gives \(dt/t\). Sum the differences
\(dt/(t-\zeta)-dt/(t-\rho\zeta)\) against \(\zeta^i\).
For \(1\le i<n\) the identity
\(\sum_{\zeta^n=1}\zeta^i/(t-\zeta)=nt^{i-1}/(t^n-1)\)
gives \(S_i\) up to a unit. For \(i=0\) the numerator is a
nonzero multiple of \(v\).

The sections \(P,v\) have no common zero and form a regular
sequence. For a nonzero weight \(1\le k<n\) use the functional
\[
 t^kF(v)\longmapsto A_k F(0)-R B_k[v^3]F .
\]
It kills \(vS_k\) and \(PS_k\), the latter having constant and top
coefficients \(RB_k,A_k\) after removal of \(t^k\). Its value on
\(S_iS_j\) is \(A_{i+j}B_iB_j\) for \(i+j<n\) and
\(-RB_{i+j-n}A_iA_j\) for \(i+j>n\). Every nonzero weight occurs
with nonzero value. The \(n-1\) functionals have disjoint weights
and exhaust the quotient dimension, so weight zero contributes nothing.

For these cyclic products, replacing \(i,j\) by \(n-i,n-j\) rescales the output of
nonzero weight \(k\) by \(-\rho^{2k-n}\), with \(1\le k<n\). This follows from
\(B_{n-i}=\rho^i A_i\) and \(A_{n-i}=\rho^{i-n}B_i\). The total
weight and the exterior face fix the product weight, so the change
rescales each row, up to the signs of reordering. Thus it suffices
to eliminate blocks of total weight \(0,\ldots,(n-1)/2\), subtracting
the exterior boundaries in each block and counting nonzero residues twice.

\paragraph{A polynomial limit in genus sixteen.}
For \(n=15\) the same multiplication law over the fields of
Section~7 at \(3\) and \(5\) gives dimensions \(5\) and \(11\),
respectively. These are upper bounds for the general smooth curve.
Since \(p\mid n\), we must justify the limit without interpreting
repeated roots as nodes.

Let \(f\) vary among monic degree-\(n\) polynomials, put \(f_\rho(t)=\rho^n
f(t/\rho)\), and for general \(f\) glue \(0\sim\infty\) and the roots of \(f\) to
their \(\rho\)-multiples. The canonical numerators in the frame \(dt/(t f f_\rho)\)
are
\[
        f f_\rho,\qquad t^i(f_\rho-\rho^{n-i}f),\quad 1\le i\le n.
\]
The latter differentials are differences of \(t^{i-1}dt/f(t)\) and its transport by
dilation. Their residues are opposite on the pairs and the potential simple pole at
infinity cancels even for \(i=n\). They form a basis by evaluating at the distinct
roots, together with \(dt/t\). At \(f=t^n-1\) the first and last
specialize to \(P,(1-R)v\), coprime also at infinity since \(P\)
has degree \(2n\). The others specialize to the \(S_i\). Their
distinct nonzero weights give independence since \(R\ne1\) and
\(A_i,B_i\ne0\) for the chosen fields. The numerators are polynomial
in the coefficients of \(f\).

At the limit the products with \(P\) and \(v\) span a space of
dimension \(2g-1\). Indeed \(PF=vG\) with \(\deg F,\deg G\le2n\)
forces \(G=cP,\ F=cv\), so the two product spaces intersect in
a line. The full product rank is at most \(3g-3\) by vanishing
of larger minors on the dense nodal open. The calculation checks
that the displayed product formula takes a nonzero value in each
nonzero residue class. Thus the \(n-1=g-2\) quotient functionals
give the reverse inequality. Both ranks are locally constant near
the limit, the first being bounded above by \(2g-1\) by commutativity.

Consequently the degree-two quotient is a vector bundle there.
Only multiplication and the resulting quotient matrix specialize.
The computation uses the formula for the products directly. On the
dense nodal open nearby the rank \(3g-3\) gives the full space of
bicanonical sections, and the two chosen sections still have no
common zero. Here the matrix therefore computes the linear strand
after regular-sequence reduction. Semicontinuity for the matrix,
followed by smoothing on this open set, gives the asserted bounds.

Through genus fifteen these arguments leave generic vanishing
undecided only at \((12,2)\). The experiments in
\cite[\href{https://arxiv.org/pdf/1803.10481v1}{Table~1 and Remark~2.1}]{BS} predict one for the dual Betti
number \(\beta_{4,6}\). The upper bound one still permits zero.

\section{Numerical checks and open cases}

At \((g,p)=(13,3)\) the ribbon has nullity \(48\) and the
dilation curve has nullity zero. A positive special nullity gives
only an upper bound on the general curve. Universal nonvanishing
in Section~5 depends on the exclusion of horizontal components.

For \(0\le q\le80\) the integer calculations compare
\eqref{eq:9} with \eqref{eq:4} and check strict decrease, summation
by parts, the maximum row valuation and the digit criterion at
primes through \(83\). The remaining checks concern the rank
identity for \eqref{eq:3}, the endpoint \(\delta=q+2\) of the
pencil inequality in Lemma~\ref{thm:7}, the Euler characteristics
of the odd and even strands, and the retained-pair count in
Theorem~\ref{thm:10}. The chain determinant recurrence and degree
congruence are tested through thickness \(81\).

For the dilation matrix modulo \(p^5\), lift the coefficients
of the defining field relation by their integer digits. In the
resulting unramified ring of degree \(r\), each entry acts by
an \(r\)-by-\(r\) matrix in the power basis. After clearing every
unit pivot, including later pivots in earlier residual columns,
divide the residual matrix by \(p\) and continue at one digit
less precision. At step \(j\) the remaining column count divided
by \(r\) counts valuations at least \(j\). Each division of a
count is exact, and the test requires every pivot to appear
within the available precision. Free complementary rows outside
\(L_q\) leave the finite elementary divisors unchanged.
\par\nobreak\medskip
\begingroup\centering
\small
\setlength{\tabcolsep}{9pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrcr@{}}
\toprule
\(q\) & \(p\) & \(r\) & Nonzero layer counts & \(L(q,p)\) \\
\midrule
2 & 2 & 3 & 1 & 1 \\
3 & 2 & 3 & none & 0 \\
3 & 3 & 2 & 6 & 6 \\
4 & 2 & 3 & 28, 18 & 46 \\
4 & 3 & 2 & 10 & 10 \\
5 & 2 & 4 & 64 & 64 \\
5 & 3 & 2 & none & 0 \\
5 & 5 & 2 & 120 & 120 \\
\bottomrule
\end{tabular}
\par\endgroup\medskip

For \(q\le4\) the five layer vectors also agree with those of
the uncompressed surface differential over the same rings.
In the basis indexed by a wedge and a last index, omit columns
whose last index exceeds each wedge entry. Each occurs with coefficient \(\pm1\)
in exactly one exterior boundary and that boundary contains no other omitted column.
This computes on a free complement of the boundaries. At fixed product weight \(i+j\)
the two coordinates of a product are \(1,\rho^i+\rho^j\), since the third is
\(\rho^{i+j}\) times the first. Reversing indices replaces the second coordinate by
\(\rho^{g-i-j}\) times itself, and carries a boundary complement to another
complement. Thus reflected blocks have the same elementary divisors.

The small lift rings need only the multiplier. At \((q,p,r)=(4,2,3)\)
its reduction has order seven, greater than \(d=6\), but
\(\mathbb F_8\) cannot contain the \(22\) distinct branches.
One may extend the field to realize the curve. The genus-eleven
N entry uses \(\mathbb F_{32}\). In this example both give nullity
\(28\). The lift has ten valuations equal to one and eighteen
equal to two, of sum \(46\).

The full calculation compares the \(132\) entries of the first
table in Section~7 with direct products on the three surfaces.
It also checks principal parts on the nodal curves through genus
ten and the alternative cokernel in Proposition~\ref{thm:9}
for the even entries through genus fourteen. The further calculations
use the five nodal examples of Section~8, the genus-seventeen
dilation matrices and the two genus-sixteen limit matrices.

Two questions remain. In even genus the critical map generally
has more rows than columns after removal of boundaries. Its
maximal minors can vanish in higher codimension. Which further
characteristics give generic vanishing? In genus sixteen the
examples settle \(2,7\) but leave \(3,5\) open here. In odd
genus, how many middle syzygies occur on the general curve at
an exceptional prime? Section~7.1 shows that even among
base-point-free systems the sum of the positive valuations need
not determine their number.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}